\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=black]{hyperref}
\hypersetup{pdftitle={Reverse hypercontractivity on sparse slices},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Bernoulli--Laplace exchange and power-entropy inequalities}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\DD}{\mathcal D}
\newcommand{\Om}{\Omega}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\newcommand{\rhot}{\rho_*}
\newcommand{\eps}{\varepsilon}
\title{Reverse hypercontractivity on sparse slices}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author.
  \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
For fixed finite real \(q<p<1\), the reverse hypercontractivity time
on uniform \(k\)-subsets of \([n]\), with each transposition at rate
\(1/n\), is \(\tau(p,q)+O_{p,q}(k/n)\) as \(k/n\to0\), \(k\ge1\).
Here \(\tau\) is the least time that suffices for resampling on every
finite probability space. We couple heat transitions at consecutive
ranks by adding one occupied label at each endpoint. The comparison
works even when \(k^2/n\) diverges. At rank one the deficit from
\(\tau\) has order \(1/n\) unless \((1-p)(1-q)=1\), when it vanishes.

We also minimize time over absolutely continuous schedules that
make power means monotone along every heat trajectory, with one
schedule for all inputs. A scalar differential equation determines
the limit of these infima, which strictly exceeds \(\tau\).
On a fixed nontrivial finite irreducible reversible
chain, the spectral time is exact for every pair of orders near zero
precisely when every gap eigenfunction has zero third moment under
the stationary law.

For functions of at most \(d\) labels the excess over the one-bit time
is at most \(C_{p,q}(d-1)/n\) at every nontrivial rank. At densities
bounded away from zero and one, normalized power-entropy costs differ
from the one-bit costs by \(O(\log n/n)\) uniformly over real orders
\(r\le1\), including the modified log-Sobolev endpoint.
\end{abstract}

\section{Introduction}

How long must a random exchange walk run before it raises the
\(q\)-mean of every positive function to at least its initial \(p\)-mean?
On the slice, observing a single label already gives a necessary time.
The label is present with probability \(k/n\), and its presence evolves
exactly by resampling. The issue is whether a function of the entire
set can force a substantially longer time. We show that the extra time
is at most of order \(k/n\) in the sparse regime.

The difficulty already appears at \(k=\lfloor n^{2/3}\rfloor\).
The probability that \(k\) independent uniform draws give distinct
labels is at most \(\exp(-k(k-1)/(2n))\), which tends to zero.
Yet a single label still predicts the limiting time. To see why,
we build both ends of the exchange walk one element at a time.

Write \(\Om_{n,k}=\{S\subseteq[n]:|S|=k\}\) and give it the uniform
law. Unless stated otherwise \(1\le k\le n/2\). Complementation
gives the corresponding results for larger nontrivial ranks.
For a transposition \(S_{xy}\) acting on functions by interchanging
labels \(x,y\), put
\begin{equation}\label{eq:generator}
 \LL_k=\frac1n\sum_{1\le x<y\le n}(I-S_{xy}),\qquad
 P_{k,t}=\exp(-t\LL_k).
\end{equation}
A centered membership bit has eigenvalue one. The exchange gradient
rules out smaller positive eigenvalues (Section~\ref{sec:extension}).
If \(K\) exchanges a uniform member with a uniform nonmember, then
\(\LL_k=a(I-K)\) with \(a=k(n-k)/n\). Thus one unit of our time
corresponds to \(a\) units for the rate-one exchange walk.

For a finite law \(\pi\) of full support, write \(\pi f\) for expectation.
For \(f>0\) define
\[
 M_r(f)=(\pi f^r)^{1/r}\quad(r\ne0),\qquad
 M_0(f)=\exp(\pi\log f).
\]
All logarithms are natural. For a reversible Markov semigroup
\(H_t=e^{-tL}\) with stationary law \(\pi\), and finite \(q<p<1\), let
\begin{equation}\label{eq:time}
 T^-_{p,q}(L)=\inf\{t\ge0:M_q(H_tf)\ge M_p(f)\ \text{for every }f>0\}.
\end{equation}
We use \(\inf\varnothing=+\infty\) for an empty set of times.
Stationary averaging increases \(M_q\) by Jensen's inequality, so a
nonempty set of admissible times is an upper interval. Continuity
includes its left endpoint. A singleton has threshold zero.

\subsection{The slice threshold}
For \(x>0\) and \(r<1\) define
\[
 F_r(x)=
 \begin{cases}(x^r-1)/r,&r\ne0,\\ \log x,&r=0,\end{cases}
 \qquad \Psi_r(x)=x-1-F_r(x).
\]
For \(\rho\in[0,1]\) put \(\Delta_\rho(x)=
\Psi_p(x)-\Psi_q(1+\rho(x-1))\). The constants in the answer are
\begin{equation}\label{eq:scalar}
 \rhot=\max\{\rho\in[0,1]:\Delta_\rho(x)\ge0\ \text{for all }x>0\},
 \qquad \tau=\tau(p,q)=-\log\rhot .
\end{equation}
We call the orders conjugate when \((1-p)(1-q)=1\), equivalently
\(0<p<1\) and \(q=p/(p-1)\).

\begin{theorem}[Exchange on the slice]\label{thm:slice}
Fix finite \(q<p<1\). For every \(1\le k\le n/2\),
\begin{equation}\label{eq:finite}
 T^-_{p,q}(\LL_k)\le \frac{\tau}{1-2(k-1)/n}.
\end{equation}
As \(k/n\to0\),
\begin{equation}\label{eq:limit}
 T^-_{p,q}(\LL_k)=\tau+O_{p,q}(k/n).
\end{equation}
For conjugate orders, \(\tau=-\log(1-p)\) and
\(T^-_{p,q}(\LL_k)\ge\tau\) at every rank in the stated range.
For nonconjugate orders the error in \eqref{eq:limit} cannot be
replaced uniformly by \(o(k/n)\). Already at rank one,
\[
 \tau-T^-_{p,q}(\LL_1)=\Theta_{p,q}(1/n).
\]
\end{theorem}

To pass from rank \(i-1\) to rank \(i\), we add a label to each
endpoint of a heat transition. The two labels have uniform marginals on
different alphabets. Their dependence is confined to the intersection
of those alphabets, where it can be compared with one-coordinate
resampling. The comparison holds at the same time at every rank.
Its source is the exchange difference of the heat flow. Removing
the two labels of the difference leaves a smaller heat flow and a
factor \(e^{-t}\). We use this same identity below to add an observed
label instead of an occupied one.

\subsection{The cost of differentiating power means}
Write \(\EE_L(f,g)=\pi(f Lg)\) and
\(\Ent_\pi(h)=\pi(h\log h)-(\pi h)\log(\pi h)\).
Define the optimal all-input cost by
\begin{align}
 B_r(L)&=\sup_{u>0,\ u\ {\rm nonconstant}}
       \frac{\Ent_\pi(u^r)}{r^2[-\EE_L(u,u^{r-1})]}
                               &&(r<1,\ r\ne0), \label{eq:cost}\\
 B_0(L)&=\sup_{u>0,\ u\ {\rm nonconstant}}
       \frac{\Var_\pi(\log u)}{2[-\EE_L(u,1/u)]}. &&\label{eq:costzero}
\end{align}
We set \(c/0=+\infty\) for \(c>0\). On a singleton the optimal cost is
zero. For example, if \(L=0\) on two states, every nonconstant positive
input is fixed and has zero energy. Both the time and the cost are then
infinite. Formula~\eqref{eq:costzero} takes the limit at each fixed input.

If the exponent is decreased from \(p\) to \(q\), the least time per
unit decrease making the derivative inequality hold for every positive
input at order \(r\) is \(B_r(L)\). Section~\ref{sec:entropy} gives the
calculation. To describe its integral, set
\begin{equation}\label{eq:J}
 \psi(v)=v\log v-v+1,\qquad W_r(x)=(x-1)(1-x^{r-1}),\qquad
 J_r(x)=\frac{\psi(x^r)}{r^2 W_r(x)}.
\end{equation}
At \(r=0\) replace \(\psi(x^r)/r^2\) by \((\log x)^2/2\), and at
\(x=1\) take \(J_r(1)=1/[2(1-r)]\). Put
\[
 B(r)=\sup_{x>0}J_r(x),\qquad I_{p,q}=\int_q^p B(r)\dd r .
\]

\begin{theorem}[Strict loss for all-input inequalities]\label{thm:cost}
For fixed finite \(q<p<1\), uniformly in \(r\in[q,p]\) as
\(k/n\to0\) with \(1\le k\le n/2\),
\begin{equation}\label{eq:uniform}
 B_r(\LL_k)=B(r)+O_{p,q}(k/n).
\end{equation}
The integrated cost satisfies
\begin{equation}\label{eq:sep}
 \int_q^p B_r(\LL_k)\dd r=I_{p,q}+O_{p,q}(k/n),
 \qquad I_{p,q}>\tau(p,q).
\end{equation}
\end{theorem}

At \(p=1/2,\ q=-1\) the limiting time is \(\log 2\), strictly less
than the integrated cost. Can one recover the missing time by testing
the derivative only on functions reached by the heat flow? We require
one absolutely continuous schedule for every initial function. If
\(K_{p,q}\) denotes the limit of the infimal times of such schedules,
then
\[
 \tau(p,q)<K_{p,q}\le I_{p,q}
\]
for every fixed pair of orders, and the second inequality can be an
equality (Theorem~\ref{thm:range}). Off conjugacy, equality on the
left would force a scalar contact to maximize the differential
quotient throughout an interval of orders.

At finite size a third moment distinguishes the cases. Below half
rank the centered membership bit has nonzero third moment and even
the heat-flow bound is strict. At half rank every gap eigenfunction
is odd under complementation. At each fixed size this symmetry gives
the exact spectral time on an interval about zero
(Theorem~\ref{thm:finite}).

\subsection{Positive densities}
How accurately does one bit predict the entropy cost? If
\(A_r(\theta)\) is the cost for resampling a Bernoulli variable of
mean \(\theta\), then Theorem~\ref{thm:dense} gives
\[
 0\le B_r(\LL_k)-A_r(k/n)
       \le C_{\delta,p,q}\frac{\log n}{n}
 \qquad(\delta\le k/n\le1/2,\ q\le r\le p).
\]
In fact the error for \((1-r)B_r\) is uniform over all \(r<1\)
and extends to the modified log-Sobolev inequality. At small densities
a bound on the likelihood ratio of a uniformly marked member helps give
the all-rank error \(O(\log\log n/(\log n)^2)\). In the interior we
reveal sites in random order. Even under a tilt, the occupation
covariances have zero row sums because the rank is fixed. This cancels
the one-variable terms in a tangent estimate.
At half rank the one-bit costs integrate to the spectral lower bound,
so the time is \(\frac12\log((1-q)/(1-p))+O_{p,q}(\log n/n)\).
Theorem~\ref{thm:stability} identifies the finite half ranks and
orders at which arbitrarily small perturbations violate the spectral
entropy bound. At other fixed interior densities the integrated
one-bit cost strictly exceeds the one-bit time.

How many labels must we observe to detect a longer time? For \(d\)
labels the excess over the one-bit time is \(O_{p,q}((d-1)/n)\)
at every nontrivial rank (Theorem~\ref{thm:block}). Given the observed
words at both ends, the next two bits may have different biases.
We factor their transition through resampling at one of these biases.
A single time works for every prefix, so the errors do not add.

\subsection{Relation to previous work}
Gross~\cite[Lemma~1.1 and Theorem~1]{Gross} differentiated a moving
norm to pass from logarithmic Sobolev inequalities to forward
hypercontractivity. Mossel, Oleszkiewicz and Sen~\cite{MOS} derived
reverse hypercontractivity from entropy bounds for finite semigroups
and treated Bernoulli--Laplace exchange in Section~9.7. For resampling
and its products their Corollary~1.11 gives the sufficient time
\(\log((1-q)/(1-p))\). Theorem~1.12 improves it when \(q\ge0\) or
\(p\le0\). Their scalar inequality (7.1) is
\(\Delta_\rho(x)\ge0\) in the variable \(x-1\) at a prescribed
correlation.

Chen, Liu and Saloff-Coste~\cite[Theorem~1.1 and the discussion
following it]{CLS} attribute the third-moment obstruction for the
classical logarithmic Sobolev constant to Rothaus. For forward
hypercontractivity, equality at the spectral time for even one
pair forces the third moment to vanish on the entire gap eigenspace
\cite[Section~2.1, after Definition~2.1]{Cao}. In the reverse problem
the endpoint cubic vanishes automatically at conjugate orders.
Off that curve it gives necessity. Near zero we prove sufficiency
by controlling the fourth-order remainder.

Correia~\cite[Theorems~2 and~3]{Correia} determined the resampling
threshold from the least atom for finite real \(q<p<1\), using
duality to orient the orders. His expansion (5.2) is in correlation.
For least atom \(m\), a gain \(cm+O(m^2)\) over \(\rhot\)
gives a time deficit \(cm/\rhot+O(m^2)\), in particular at rank one with \(m=1/n\).
We give a direct proof on both sides of \(x=1\). Our problem is to
transfer the sharp uniform time to sampling without replacement.

Liu~\cite[Appendix, (100)--(106) in the full paper]{Liu} projected
random transpositions onto type classes, including binary slices.
His displayed generator sums over ordered pairs. In our clock,
Salez~\cite[(1.2) and Lemma~1.3]{Salez}
gives \(\Ent_\pi(h)\le\EE_{\LL_k}(h,\log h)\). In the convention of
Mossel, Oleszkiewicz and Sen~\cite[Definition~1.3 and
Theorem~1.10]{MOS}, the modified log-Sobolev constant \(C\) enters
both bounds as \(C/4\). Thus \(C=4\) suffices here, giving time \(\log((1-q)/(1-p))\).
Two related sharp estimates use different energies. Eriksson
\cite[Theorem~1]{Eriksson} treats the entropy of a square with the
classical Dirichlet form. Li~\cite[Theorem~1]{Li} sums conditional
entropies with unit weight on each unordered pair of sites.

At the modified log-Sobolev endpoint, Mergen~\cite[Theorem~1]{Mergen}
announced the one-bit asymptotic. Each swap there has rate \(1/n^2\),
so \(n\rho_0(n,k)\) in that work is the reciprocal of our endpoint
cost. The announcement gives errors \(O(\log\log n/(\log n)^2)\)
and \(O(\min(k,n-k)^{-1/2})\), as well as a sparse expansion.
At half rank the announced rate \(2-O(n^{-1/2})\) would already give
the time limit with error \(O_{p,q}(n^{-1/2})\) by the same
implication~\cite[Theorem~1.10]{MOS}.
Mergen~\cite[abstract]{Mergen} describes clipped log odds and
random-order revelation.
The variance recursion in Eriksson~\cite[Lemmas~2 and~3]{Eriksson}
also uses the zero row sums of conditional covariances. In
Section~\ref{sec:dense} we retain a quadratic deficit at the binary
optimum to absorb the covariance error. This gives \(O(\log n/n)\)
in the interior for the whole family of normalized power energies,
including the modified endpoint.

Dikstein and Hopkins~\cite[Theorem~6.1 and Corollary~9.17 in the
full paper]{DH} obtain reverse inequalities for noise operators on
high-dimensional expanders. Allowing a multiplicative constant,
they exhibit a family with vanishing modified log-Sobolev rate.
Here the comparison has constant one. The limiting time in
\eqref{eq:limit} and the integrated cost in \eqref{eq:sep} are both
finite and differ strictly for each pair of orders. Our proofs do
not rely on the estimates cited above.

\section{The resampling comparison}\label{sec:resample}

Let \(\Pi f=\pi f\) denote the constant projection and write
\(R_\rho=\Pi+\rho(I-\Pi)\). The uniform resampling problem has two
useful tests. A small perturbation of a constant detects the spectral
constraint. Changing the value by a fixed amount on a set of small
mass detects the full scalar constraint.

\begin{lemma}\label{lem:scalar}
Let \(\rho_0=\sqrt{(1-p)/(1-q)}\). Then \(0<\rhot\le\rho_0<1\).
For every finite law and every \(0\le\rho\le\rhot\),
\begin{equation}\label{eq:resample}
 M_q(R_\rho f)\ge M_p(f)\qquad(f>0).
\end{equation}
Equality \(\rhot=\rho_0\) holds exactly for conjugate orders. Otherwise
there is a unique \(x_*\ne1\) in \((0,\infty)\) with
\(\Delta_{\rhot}(x_*)=0\), and \(\Delta_{\rhot}''(x_*)>0\).
\end{lemma}

\begin{proof}
For \(r<1\), \(F_r\) is increasing and concave in \(x\), since
\(F_r'(x)=x^{r-1}\). For fixed \(x\ne1\) the integral
\(F_r(x)=\int_0^{\log x}e^{rs}\dd s\) is strictly increasing in \(r\).
When \(x<1\) the reversed limits cancel the sign of \(s\) in the
derivative.
The function \(\Psi_r\) is strictly convex with minimum zero at 1.
Thus the feasible correlations in \eqref{eq:scalar} form a closed
initial interval. The quotient
\(\Psi_q(1+(x-1)/2)/\Psi_p(x)\) is bounded. At 1 this follows from
second derivatives, at infinity from linear growth, and at zero from
boundedness of the numerator and a positive lower bound on the
denominator. If the bound is \(M\), convexity about 1 bounds the
quotient at \(0\le\rho\le1/2\) by \(2\rho M\). This proves
\(\rhot>0\). At 1 the second derivative gives
\(\rho\le\rho_0=\sqrt{(1-p)/(1-q)}\) for every feasible \(\rho\).

Normalize \(\pi f=1\) by homogeneity. Since \(\pi R_\rho f=1\),
averaging the scalar inequality gives
\[
 F_q(M_q(R_\rho f))=\pi F_q(R_\rho f)
 \ge \pi F_p(f)=F_p(M_p(f))\ge F_q(M_p(f)).
\]
This proves \eqref{eq:resample}, including at zero and negative orders.

If \(\rho_0\) is feasible, then \(\Delta_{\rho_0}\) and its first two
derivatives vanish at 1. Nonnegativity forces the third derivative
\[
 (1-p)\big[p-2-\rho_0(q-2)\big]
\]
to vanish as well. Writing \(a=\sqrt{1-p}\) and \(b=\sqrt{1-q}\),
this says \((b-a)(1-ab)=0\). As \(b>a\), the orders are conjugate.
Conversely, for conjugate orders \(\rho_0=1-p=(2-p)/(2-q)\).
The condition \(\Delta_{\rho_0}''(x)\ge0\) reduces to
\(1-\rho_0+\rho_0x\ge x^{\rho_0}\), which follows by concavity.
The minimum at 1 therefore gives feasibility.

Suppose now that \(\rhot<\rho_0\). Consider violating points as
\(\rho\downarrow\rhot\) in a closed neighborhood of \(\rhot\)
contained in \((0,\rho_0)\). Uniformly there, the ratio
\[
 \frac{\Psi_q(1+\rho(x-1))}{\Psi_p(x)}
\]
tends to \(\rho\) at infinity and to \(\rho^2/\rho_0^2\) at 1.
Both limits are uniformly less than 1. At zero the
ratio tends uniformly to zero if \(p\le0\). If \(p>0\), the continuous
extension of \(\Delta_{\rhot}\) to zero is strictly positive there.
Indeed, its right derivative is \(-\infty\), so a zero value would
contradict feasibility. Joint continuity then excludes a neighborhood
of zero for all nearby correlations. A subsequence of the violating
points thus converges to a contact \(x_*\in(0,\infty)\setminus\{1\}\).

Finally, zeros of \(\Delta_{\rhot}''\) solve
\[
 1-\rhot+\rhot x
 =(\rhot/\rho_0)^{2/(2-q)} x^{(2-p)/(2-q)} .
\]
The right side is strictly concave, so there are at most two roots.
Both 1 and \(x_*\) are stationary zeros of \(\Delta_{\rhot}\).
Rolle's theorem gives a third stationary point strictly between them
and hence two distinct zeros of the second derivative in that open
interval. This excludes a zero of the second derivative at \(x_*\).
A further contact would give at least four distinct zeros of the
second derivative by the same argument.
\end{proof}

\begin{lemma}[A rare event]\label{lem:rare}
On a two-point law with masses \(\eps,1-\eps\), \(0<\eps<1\),
and for \(0\le\rho\le1\), validity of
\eqref{eq:resample} for every positive input requires
\(\rho\le\rho_0\) and, as \(\eps\downarrow0\),
\(\rho\le\rhot+O_{p,q}(\eps)\).
\end{lemma}

\begin{proof}
For a nonzero centered \(v\),
\(M_r(1+zv)=1+(r-1)z^2\pi(v^2)/2+O(z^3)\).
Replacing \(z\) by \(\rho z\) on the output side gives the first
bound, which also suffices in the conjugate case.

For the other case let \(f\) take values \(x,1\), with \(x\) on the
rare point. Expansion at \(\eps=0\) gives
\begin{align*}
 M_p(f)&=1+\eps F_p(x)+O(\eps^2),\\
 M_q(R_\rho f)&=1+\eps\big[x-1-\Psi_q(1+\rho(x-1))\big]+O(\eps^2).
\end{align*}
Indeed the common value after resampling is \(1+(1-\rho)\eps(x-1)\),
and the rare value is this plus \(\rho(x-1)\). The expansions hold
also for the geometric mean, with uniform remainders for fixed \(x\)
and \(\rho\) near \(\rhot\). The difference of the means is therefore
\(\eps\Delta_\rho(x)+O(\eps^2)\). At \(x=x_*\) the linear coefficient
vanishes at \(\rhot\), with
\[
 -\partial_\rho\Delta_\rho(x_*)\big|_{\rho=\rhot}
 =(x_*-1)\big[1-(1+\rhot(x_*-1))^{q-1}\big]>0 .
\]
Taking \(\rho=\rhot+C\eps\) for a sufficiently large fixed \(C\)
violates \eqref{eq:resample} for all sufficiently small \(\eps\).
Larger correlations also fail since \(R_\sigma R_\rho=R_{\sigma\rho}\)
and stationary averaging increases \(M_q\).
\end{proof}

\subsection{The size of the rank-one error}

At rank one, \(\LL_1=I-\Pi\) on the uniform \(n\)-point space.
The preceding lemmas give \(\tau-O_{p,q}(1/n)\le T^-_{p,q}(\LL_1)
\le\tau\), with equality to \(\tau\) for conjugate orders. Otherwise,
to approach the second scalar contact an input of mean one must put
at least one atom away from 1. Its mass \(1/n\) accounts for the
gain in correlation below.

\begin{proposition}\label{prop:one}
If \((1-p)(1-q)\ne1\), there is a constant \(c=c(p,q)>0\)
such that \(R_{\rhot+c/n}\) satisfies \eqref{eq:resample} on the
uniform \(n\)-point space for all \(n\ge2\). In particular,
\(\tau-T^-_{p,q}(\LL_1)=\Theta_{p,q}(1/n)\).
\end{proposition}

\begin{proof}
By homogeneity \(\pi f=1\) may be assumed. With \(h=M_p(f)\le1\)
and \(D=\pi\Psi_p(f)=-F_p(h)\), the available margin is
\begin{equation}\label{eq:margin}
 \pi F_q(R_{\rhot}f)-F_q(h)
 =\pi\Delta_{\rhot}(f)+F_p(h)-F_q(h).
\end{equation}
For \(0<h\le1\) there is a constant \(c_1>0\) such that
\[
 F_p(h)-F_q(h)\ge c_1 D\min\{D,1\}.
\]
Near 1 the left side is asymptotic to \((p-q)(1-h)^2/2\) and
\(D\sim1-h\). As \(h\downarrow0\), if \(p>0\) then \(D\to1/p\)
and the difference has a positive or infinite limit. If \(p\le0\),
then \(-F_q(h)/D\to\infty\). Strict positivity and continuity cover
the remaining compact interval.

Since \(\Delta_{\rhot}''(1)>0\), we have
\(\Delta_{\rhot}\ge c_2\Psi_p\) on a fixed neighborhood of 1.
If all values lie there, the first term in \eqref{eq:margin} is at
least \(c_2D\). Otherwise \(\Psi_p\) is bounded below by a positive
constant at some coordinate, giving \(D\ge c_3/n\). In both cases
the margin is at least \(c_4D/n\).

Fix \(\rho_1\in(\rhot,1)\). Uniformly for \(\rhot\le\rho\le\rho_1\),
\[
 0\le\partial_\rho\Psi_q(1+\rho(x-1))
 =(x-1)\big[1-(1+\rho(x-1))^{q-1}\big]\le C\Psi_p(x).
\]
The middle expression is bounded near zero, quadratic at 1 and
\(O(x)\) at infinity, which proves the comparison. Thus increasing
\(\rho\) by \(c/n\) costs at most \(CcD/n\) in \eqref{eq:margin}.
For \(Cc<c_4\) and \(\rhot+c/2\le\rho_1\), this leaves a
nonnegative margin for every \(n\ge2\). The time deficit is at
least \(\log(1+c/(n\rhot))\). Lemma~\ref{lem:rare} with \(\eps=1/n\)
gives the matching upper order.
\end{proof}

\section{Extending the slice heat kernel}\label{sec:extension}

Suppose that \(A,B\) are the endpoints of a stationary heat transition
at rank \(i-1\). To extend this transition to rank \(i\), we need
labels \(x\notin A\) and \(y\notin B\). Adding them independently
would average out all information about the two marks. At rank one,
for example, this would give independent endpoints at every time.
We recover the missing term by writing it as a sum of products of
differences on the common alphabet.

\subsection{The conditional transition}
Fix \(1\le k\le n/2\), \(1\le i\le k\) and \(t>0\). Use
\eqref{eq:generator} at every rank, with \(P_{0,t}=I\) on the
singleton \(\{\varnothing\}\). A superscript \((-uv)\) means that
the labels \(u,v\) are deleted and the sum runs over the remaining
transpositions, still with denominator \(n\). Write
\[
 m=n-i+1,\qquad D_A=[n]\setminus A,\qquad
 C=D_A\cap D_B,\qquad c=|C|
\]
for \(A,B\in\Om_{n,i-1}\). We have \(c\ge n-2i+2\ge2\).
Choose any distinct \(u,v\in C\) and define
\begin{equation}\label{eq:b}
 b_{AB}=e^{-t}\frac{P^{(-uv)}_{i-1,t}(A,B)}{P_{i-1,t}(A,B)} .
\end{equation}
The denominator is positive by connectivity and \(t>0\). Permutations
fixing \(A,B\) pointwise show that the choice of the deleted pair
does not matter. At time zero we have no need to form this ratio.

\begin{lemma}[One-element extension]\label{lem:extend}
The matrix with rows \(x\in D_A\) and columns \(y\in D_B\) given by
\begin{equation}\label{eq:T}
 T_{AB}(x,y)=\frac1m+
 \frac{b_{AB}}m\ind_{\{x,y\in C\}}\big(c\ind_{\{x=y\}}-1\big)
\end{equation}
is doubly stochastic, and
\begin{equation}\label{eq:bound}
 0\le b_{AB}\le \exp\big(-t(1-2(i-1)/n)\big).
\end{equation}
Let \(A\) be uniform and \(B\) have conditional law
\(P_{i-1,t}(A,\cdot)\). With \(f_A(x)=f(A\cup\{x\})\), we have
\begin{equation}\label{eq:extend}
 \ip{f}{P_{i,t}g}_{i}
   =\E_{A,B}\ip{f_A}{T_{AB}g_B}_{D_A}
\end{equation}
for all functions on \(\Om_{n,i}\). Inner products use the uniform
probability on the indicated space.
\end{lemma}

\begin{proof}
First we calculate the contribution from adding independent uniform
labels. Let \(Uf(A)=m^{-1}\sum_{x\in D_A}f_A(x)\). The adjoint \(U^*\)
deletes a uniform element of an \(i\)-set. Equivariance under
transpositions gives \(UP_{i,t}=P_{i-1,t}U\). The diagonal entries of
\(U^*U\) are \(1/m\) and each exchange neighbor has entry \(1/(im)\),
so
\[
 U^*U=I-\frac{n}{im}\LL_i .
\]
Thus the constant term of \eqref{eq:T} contributes
\[
 \ip{Uf}{P_{i-1,t}Ug}_{i-1}
 =\ip{f}{P_{i,t}g}_i-\frac{n}{im}\ip{f}{\LL_i P_{i,t}g}_i .
\]

To recover the subtracted term put
\(\nabla_{uv}f(A)=f_A(u)-f_A(v)\) on sets avoiding \(u,v\).
The generators satisfy
\begin{equation}\label{eq:grad}
 \nabla_{uv}\LL_i=(I+\LL_{i-1}^{(-uv)})\nabla_{uv}.
\end{equation}
Indeed, the transpositions avoiding \(u,v\) give the smaller generator.
Before division by \(n\), the transposition of \(u,v\) contributes
twice the difference. For each remaining label \(z\), the two terms
from interchanging \(z\) with \(u\) and with \(v\) together contribute
one difference. The two extra evaluations cancel at the common set
\(A\cup\{z\}\) if \(z\notin A\), and at
\((A\setminus\{z\})\cup\{u,v\}\) if \(z\in A\).
The total coefficient is \((2+n-2)/n=1\).

Exponentiating \eqref{eq:grad} gives
\(\nabla_{uv}P_{i,t}=e^{-t}P^{(-uv)}_{i-1,t}\nabla_{uv}\).
In the Dirichlet form the two orientations of each exchange cancel
the factor \(1/2\). Hence
\[
 \ip{f}{\LL_iP_{i,t}g}_i
 =\frac{e^{-t}}{n\binom ni}
   \sum_{u<v}\ \sum_{\substack{A,B\in\Om_{n,i-1}\\
                       (A\cup B)\cap\{u,v\}=\varnothing}}
   \nabla_{uv}f(A)\, P^{(-uv)}_{i-1,t}(A,B)\,\nabla_{uv}g(B).
\]
Multiplying by \(n/(im)\) and using
\(i\binom ni=m\binom n{i-1}\) leaves the prefactor
\(e^{-t}/(m^2\binom n{i-1})\). For fixed \(A,B\) the deleted
probability is constant over the pairs in \(C\), and
\[
 \sum_{\substack{u<v\\u,v\in C}}\nabla_{uv}f(A)\nabla_{uv}g(B)
 =c\sum_{x\in C}f_A(x)g_B(x)
    -\Big(\sum_{x\in C}f_A(x)\Big)\Big(\sum_{y\in C}g_B(y)\Big).
\]
Substitution of \eqref{eq:b} identifies precisely the correction
term in \eqref{eq:T}, proving \eqref{eq:extend}.

Finally, a set avoiding \(u,v\) exits that family at rate \(2(i-1)/n\).
The positive generator killed on exit is therefore
\(\LL_{i-1}^{(-uv)}+(2(i-1)/n)I\). Counting just the paths that
stay in the family gives
\[
 P_{i-1,t}(A,B)\ge e^{-2(i-1)t/n}P^{(-uv)}_{i-1,t}(A,B).
\]
This proves \eqref{eq:bound}. The correction in \eqref{eq:T} has
zero row and column sums, and the smallest entry is
\((1-b_{AB})/m\ge0\).
\end{proof}

For \(A=B\), the two return probabilities in \eqref{eq:b} have
initial derivatives differing by \(2(i-1)/n\), the exit rate above.
Thus \(b_{AA}=1-(1-2(i-1)/n)t+O_{n,i}(t^2)\) as \(t\downarrow0\).
The exponent in \eqref{eq:bound} cannot be increased in a bound of
this form valid for all \(A,B,t>0\).

\subsection{Conditional means on the slice}

We use two consequences of concavity. First, if \(0<b_{AB}\le\rho\le1\),
replace \(b_{AB}\) in \eqref{eq:T} by \(b_{AB}/\rho\) to obtain a
doubly stochastic matrix \(V\). Since its columns sum to one,
\(T_{AB}=R_\rho V\), where resampling is on \(D_A\).
The same factorization works for \(b_{AB}=0\) and \(\rho>0\).
For \(\rho=\rhot\), Lemma~\ref{lem:scalar} and Jensen's inequality
then imply, whenever \(b_{AB}\le\rhot\),
\begin{equation}\label{eq:fiber}
 M_q^{D_A}(T_{AB}g_B)\ge M_p^{D_A}(Vg_B)
                        \ge M_p^{D_B}(g_B).
\end{equation}

Second, for \(r<1\) the map \(z\mapsto M_r(z)\) is concave on positive
vectors. For \(r\ne0\) its second derivative in direction \(v\) is
\[
 (r-1)M_r(z)^{1-r}
 \left(\pi(z^{r-2}v^2)-\frac{(\pi(z^{r-1}v))^2}{\pi z^r}\right)
 \le0
\]
by Cauchy--Schwarz. The pointwise limit as \(r\to0\) preserves
concavity. Superscripts on means will specify the variable or its law.

\begin{proof}[Proof of Theorem~\ref{thm:slice}]
The sufficient bound in \eqref{eq:bound} is weakest at rank \(k\); hence a single \(t\ge\tau/(1-2(k-1)/n)\) gives
\eqref{eq:fiber} at every level \(1\le i\le k\). We induct on \(i\)
from the singleton at rank zero. For \(g>0\) on \(\Om_{n,i}\), put
\[
 w(A,x)=\E_{B\mid A}\big[(T_{AB}g_B)(x)\big],\qquad
 G(B)=M_p^{D_B}(g_B).
\]
Given \(A\), take \(x\) uniform in \(D_A\), independently of \(B\).
Then \(S=A\cup\{x\}\) is uniform. Testing \eqref{eq:extend} against
every \(f(S)\) identifies
\[
 (P_{i,t}g)(S)=\E[w(A,x)\mid S].
\]
In particular we average over the possible marks of \(S\) before
comparing the means. Concavity and \eqref{eq:fiber} give
\[
 M_q^{D_A}(w(A,\cdot))\ge
 \E_{B\mid A}M_q^{D_A}(T_{AB}g_B)
 \ge (P_{i-1,t}G)(A).
\]
Conditional averaging, monotonicity in each coordinate and the
induction hypothesis now yield
\begin{align*}
 M_q(P_{i,t}g)
 &\ge M_q^A\big(M_q^{D_A}(w(A,\cdot))\big)
 \ge M_q^A(P_{i-1,t}G)\\
 &\ge M_p^B(G)=M_p(g).
\end{align*}
The first and last steps use the identity for nested means of the
same order, which at zero follows by averaging logarithms.
This proves \eqref{eq:finite}.

For the lower bound, the event \(\{1\in S\}\) has mass \(\eps=k/n\).
Its entry rate is \(k/n\) and its exit rate is \((n-k)/n\).
Consequently its centered indicator is an eigenfunction with
eigenvalue 1. This is the spectral gap, since any nonconstant
eigenfunction has a nonzero difference along some exchange, and
\eqref{eq:grad} makes its eigenvalue at least 1 since the smaller
generator is positive semidefinite. On functions of this event \(P_{k,t}\) acts as
\(R_{e^{-t}}\). Lemma~\ref{lem:rare} gives \(t\ge\tau-O_{p,q}(\eps)\)
at any admissible time, and \(t\ge\tau\) for conjugate orders.
Conversely \eqref{eq:finite} gives \(T^-_{p,q}(\LL_k)\le
\tau+O_{p,q}(\eps)\). These bounds prove \eqref{eq:limit}, and
Proposition~\ref{prop:one} rules out a uniform \(o(\eps)\) error
off conjugacy.
\end{proof}

Off conjugacy, each alphabet has size \(2\le m\le n\), so
Proposition~\ref{prop:one} allows \(\rhot+c/m\) and hence
\(\rho=\rhot+c/n\) in \eqref{eq:fiber}. Recomputing the common
time from \eqref{eq:bound} at this correlation gives
\[
 T^-_{p,q}(\LL_k)\le
 \frac{-\log(\rhot+c/n)}{1-2(k-1)/n}.
\]
\section{Optimal power-entropy costs on the slice}\label{sec:entropy}

\subsection{The differential inequality}

What is the cost of replacing one endpoint comparison by derivative
bounds at every intermediate order? For \(u=e^{-tL}f\), \(f>0\),
and \(r\ne0\), differentiation at
fixed \(t\) and at fixed \(r\), respectively, gives
\begin{equation}\label{eq:deriv}
 \partial_r\log M_r(u)=\frac{\Ent_\pi(u^r)}{r^2\pi u^r},
 \qquad
 \partial_t\log M_r(u)=\frac{-\EE_L(u,u^{r-1})}{\pi u^r}.
\end{equation}
The first identity follows from \(\log M_r(u)=r^{-1}\log\pi u^r\),
and the second uses reversibility. At zero the derivatives are
\(\Var_\pi(\log u)/2\) and \(-\EE_L(u,1/u)\), by Taylor expansion.
In particular both are nonnegative for \(r<1\). For the time
derivative this follows from the edge formula
\[
 \EE_L(f,g)=\frac12\sum_{x\ne y}\pi(x)(-L_{xy})
                         (f(x)-f(y))(g(x)-g(y)).
\]

Parameterize time by the exponent, with
\(t(r)=\int_r^p b(s)\dd s\) for a nonnegative integrable \(b\).
The derivative of \(\log M_r(e^{-t(r)L}f)\) in \(r\) is the first
quantity in \eqref{eq:deriv} minus \(b(r)\) times the second, almost
everywhere. Requiring this difference to be nonpositive for every
\(u>0\) at the given order is exactly the condition \(b(r)\ge B_r(L)\).
For a fixed order the quotient is continuous at positive nonconstant
vectors of nonzero energy and tends to infinity at a zero of the
energy there, since the numerator is positive. Thus the supremum may
be taken over nonconstant positive rational vectors. Each quotient
is measurable in the order, including the assigned value at zero.
When \(B_r(L)\) is integrable we may take \(b(r)=B_r(L)\). Absolute
continuity and integration from \(q\) to \(p\) give
\begin{equation}\label{eq:integrate}
 T^-_{p,q}(L)\le \int_q^p B_r(L)\dd r .
\end{equation}
At zero, the Taylor series for \(\log\pi u^r\) has zero constant term,
so its quotient by \(r\) extends smoothly. One can also integrate on
either side of zero and join the inequalities by continuity.
An infinite integral gives no finite time bound.

\subsection{The scalar cost}

For resampling the energy splits into a sum of one-coordinate terms
and a product of two Jensen deficits. Keeping the sum alone gives
the scalar quotient \(J_r\) in \eqref{eq:J}.

\begin{lemma}\label{lem:B}
On each compact interval \([q,p]\subset(-\infty,1)\), \(B(r)\) is
finite and continuous. All maxima of \(J_r\) lie in a common compact
subinterval of \((0,\infty)\). Moreover
\begin{equation}\label{eq:localcost}
 B(0)=\tfrac12,\qquad B(r)>\frac1{2(1-r)}\quad(r<1,\ r\ne0).
\end{equation}
For independent resampling on any finite law, \(B_r(I-\Pi)\le B(r)\).
\end{lemma}

\begin{proof}
For \(x>0\) one has
\begin{equation}\label{eq:integral}
 \frac{\psi(x^r)}{r^2}=(\log x)^2\int_0^1 v x^{rv}\dd v ,
\end{equation}
including at \(r=0\) by continuation. This follows by integrating
the derivative of \(\psi(e^s)\). Put \(\alpha=1-\max\{p,0\}>0\).
For large \(x\), \(W_r(x)\) is bounded below by a constant times
\(x\), and for small \(x\) by a constant times \(x^{r-1}\), uniformly
in \(r\in[q,p]\). Bounding \(x^{rv}\) by \(\max(1,x^r)\) gives
\[
 J_r(x)=
 \begin{cases}
 O_{p,q}((\log x)^2 x^{-\alpha}),&x\to\infty,\\
 O_{p,q}((\log x)^2 x^\alpha),&x\downarrow0 .
 \end{cases}
\]
Near 1 the expansion, uniform on this interval of orders, is
\begin{equation}\label{eq:expand}
 J_r(1+z)=\frac1{2(1-r)}\left(1+\frac{rz}{6}
                                      +O_{p,q}(z^2)\right).
\end{equation}
Indeed, after removing the leading quadratic terms the linear
coefficients in the numerator and denominator are \(2r/3-1\) and
\((r-2)/2\), respectively. Thus \(J_r\) is jointly continuous after
extension and \(J_r(1)\) has a positive uniform lower bound. The two
tail bounds give the common compact interval, and continuity of the
maximum follows. For \(r\ne0\) choose small \(z\) of the sign of \(r\).
At zero, \(J_0(e^s)=s^2/(8\sinh^2(s/2))\le1/2\). Its derivative in
\(s\) is strictly negative for \(s>0\), since \(\tanh(s/2)<s/2\),
and strictly positive for \(s<0\).
This proves \eqref{eq:localcost}.

For \(r\ne0\) set \(h=u^r/(\pi u^r)\), a positive density of mean one.
For any reversible generator put
\[
 \DD_{r,L}(h)=-\EE_L(h^{1/r},h^{1-1/r}).
\]
Then \eqref{eq:cost} is the supremum of
\(\Ent_\pi(h)/(r^2\DD_{r,L}(h))\) over nonconstant positive densities.
For independent resampling,
\[
 \DD_{r,I-\Pi}(h)=(\pi h^{1/r})(\pi h^{1-1/r})-1
 \ \ge\ \pi W_r(h^{1/r}).
\]
In fact, the two moments are at least one by Jensen's inequality,
and their sum minus two is the right side. Since
\(\Ent_\pi(h)=\pi\psi(h)\), \eqref{eq:J} gives the desired estimate.
For \(r=0\), let \(r\to0\) at each fixed input \(u\) in the inequality
before taking the supremum.
\end{proof}

The product of the two Jensen deficits explains a finite-size
loss. On the uniform \(n\)-point space,
\[
 B(r)-B_r(I-\Pi)=\Theta(1/n)
\]
uniformly on any compact set of orders below one avoiding zero.
The upper estimate on the difference follows from the binary test
in Section~\ref{sec:lower}. For the other direction write
\(Z=\pi W_r(h^{1/r})\). The denominator before multiplication by
\(r^2\) is exactly \(Z+UV\), where
\(U=\pi h^{1/r}-1\) and \(V=\pi h^{1-1/r}-1\).
By \eqref{eq:localcost}, continuity and the uniform tail bounds,
there is a compact set of \(x\)'s avoiding \(0,1\) outside which
\(J_r(x)\le B(r)-c\) for some uniform \(c>0\). If the points with
\(x=h^{1/r}\) in this set account for less than half of \(Z\), the
quotient loses at least \(c/2\). Otherwise \(Z\ge c'/n\), and
\(U,V\ge c''Z\). Indeed, subtracting the tangent at 1 from each
of the two strictly convex powers of \(h\) leaves nonnegative
functions, each bounded below on this set by a positive multiple
of \(W_r(x)\), uniformly in \(r\). Thus \(UV/Z\ge (c'')^2Z\ge c_0/n\).
Multiplication by \(Z/(Z+UV)\) costs at least
\(B(r)c_0/(n+c_0)\) relative to the upper bound \(B(r)\).

\subsection{Conditioning on a uniform member}

The upper estimate for the slice comes from revealing a single member
of the set. There are two contributions to entropy, one from the
revealed label and one from the remaining set. The cost of the first
can be charged to an ordinary exchange because a transposition maps
one conditional law exactly to the other.

\begin{proposition}\label{prop:upper}
For \(1\le k\le n/2\) and \(r<1\),
\begin{equation}\label{eq:harmonic}
 B_r(\LL_k)\le B(r)\frac nk\sum_{j=1}^k\frac1{n-k+j}
                \le\frac{B(r)}{1-k/n}.
\end{equation}
\end{proposition}

\begin{proof}
For \(r\ne0\) write \(s=1/r\). The edge integrand of
\(\DD_{r,L}\), apart from the rate and the factor \(1/2\), is
\[
 Q_s(x,y)=x^s y^{1-s}+y^s x^{1-s}-x-y
         =-(x^s-y^s)(x^{1-s}-y^{1-s}).
\]
It is nonnegative, homogeneous of degree one and jointly convex.
Indeed \(s<0\) or \(s>1\), so \(z^s\) is convex. In a convex combination
of pairs \((x,y)\), Jensen's inequality with weights proportional to
the weighted \(y\)'s gives convexity of \(y(x/y)^s\). Interchanging
the variables gives the other term.

Work for the moment with the rate-one generator \(L_{n,k}=I-K\).
Let \(X\) be uniform on \(\Om_{n,k}\), let \(Z\) be a uniform member
of \(X\), and write \(h_z=\E[h(X)\mid Z=z]\) for a density \(h\).
Then \(Z\) is uniform on \([n]\), and conditional on \(Z=z\) the set
\(X\) is uniform among those containing \(z\). Splitting the logarithm
gives
\begin{equation}\label{eq:chain}
 \Ent(h)=\Ent(h_Z)+\E_Z\big[h_Z\Ent_{X\mid Z}(h/h_Z)\big].
\end{equation}
Let \(Z'\) be an independent uniform label and let \(Y\) be obtained
from \(X\) by interchanging \(Z,Z'\), doing nothing if they agree.
Given \(Z,Z'\), this is a bijection of the respective fibers. Hence
\[
 \frac12\E Q_s(h_Z,h_{Z'})
 \le\frac12\E Q_s(h(X),h(Y))
 =\frac{n-k}{n}\DD_{r,L_{n,k}}(h).
\]
The last equality holds because \(Y\ne X\) exactly when \(Z'\notin X\),
and conditional on moving we have a uniform directed exchange.
By Lemma~\ref{lem:B}, the first term of \eqref{eq:chain} is at most
\(r^2 B(r)\) times the left side.

For \(k>1\), the second term uses the rate-one walk on
\(\Om_{n-1,k-1}\) after fixing the marked label. Homogeneity of
\(Q_s\) cancels \(h_Z\). The average of the conditional directed
edges is uniform on the original directed edges, since permutations
act transitively on them and preserve the experiment. This bounds
the second term by
\(r^2 B_r(L_{n-1,k-1})\DD_{r,L_{n,k}}(h)\). For \(k=1\) the
conditional law is a singleton and the term vanishes. Iterating,
with \(n-k\) unchanged, yields
\[
 B_r(L_{n,k})\le B(r)\sum_{j=1}^k\frac{n-k}{n-k+j}.
\]
The conversion factor \(1/a=n/[k(n-k)]\) gives \eqref{eq:harmonic}.
The limit at each fixed \(u\) covers order zero.
In fact, \(B_0(\LL_k)=1/2\). The inequality
\(-(x-y)(1/x-1/y)\ge(\log x-\log y)^2\) follows from
\(2|\sinh(s/2)|\ge |s|\) with \(s=\log(x/y)\). The gap-one
Poincar\'e inequality applied to \(\log u\) gives the upper bound,
and perturbing a constant in a first eigenfunction gives equality
in the limit.
\end{proof}

\subsection{A matching lower bound}\label{sec:lower}

The rare label that tests the time also nearly attains the scalar
cost. Let \(u=x\) on \(\{1\in S\}\) and \(u=1\) elsewhere, with
\(x>0\), \(x\ne1\), and \(\eps=k/n\). For \(r\ne0\) write
\(v=x^r\) and \(m_v=1+\eps(v-1)\). The entropy equals
\(\eps\psi(v)-\psi(m_v)\). The Dirichlet energy of the event
indicator is \(\eps(1-\eps)\), by its centered eigenfunction.
Thus the quotient in \eqref{eq:cost} is exactly
\begin{equation}\label{eq:lower}
 \frac{J_r(x)}{1-\eps}
   \left(1-\frac{\psi(1+\eps(x^r-1))}{\eps\psi(x^r)}\right).
\end{equation}
For \(r\ne0\) every maximizer \(x\) of \(J_r\) differs from 1
by \eqref{eq:localcost}. Lemma~\ref{lem:B} confines \(x\), and hence
\(v,m_v\), to a fixed compact subinterval of \((0,\infty)\).
On this range \(\psi(w)\) is bounded above and below by positive
multiples of \((w-1)^2\), since \(\psi''(w)=1/w\).
In particular the fraction subtracted from one is at most
\(C_{p,q}\eps\), even if \(r\) approaches zero. This proves
\(B_r(\LL_k)\ge B(r)-O_{p,q}(\eps)\). The zero case follows from
\(B_0(\LL_k)=B(0)=1/2\). Together with \eqref{eq:harmonic} this
proves \eqref{eq:uniform} and the integral estimate in
\eqref{eq:sep}. At rank one the integrated error
\(I_{p,q}-\int_q^p B_r(\LL_1)\dd r\) has order \(1/n\).
Indeed the integrand difference is nonnegative everywhere and the
finite-alphabet estimate applies on a subinterval avoiding zero.

Combining \eqref{eq:integrate} and \eqref{eq:harmonic} gives a second
upper bound on the time, useful near half rank. Integral comparison
bounds the harmonic factor by \((n/k)\log(n/(n-k))\), increasing
to \(2\log 2\) as \(k/n\) increases to \(1/2\). By complementation,
\(2(\log 2) I_{p,q}\) suffices at every nontrivial rank.
It remains to prove the strict inequality in \eqref{eq:sep}.

\section{What is lost by differentiation}\label{sec:strict}

A derivative bound can use the time already spent smoothing the
input. We show that this extra information cannot recover the sharp
sparse time if the schedule must work for every input.

For \(b\ge0\) integrable let \(t(r)=\int_r^p b(v)\dd v\). Define
\(T^{\rm ran}_{p,q}(L)\) as the infimum of \(t(q)\) over schedules
satisfying, for almost every \(r\) and all \(f>0\),
\[
 \frac{\mathrm d}{\mathrm dr}\log M_r(H_{t(r)}f)\le0 .
\]
The derivative here is the one in Section~\ref{sec:entropy}.
Allowing the exceptional set to depend on \(f\) gives the same
infimum. Indeed, outside the union of the exceptional sets for
positive rational vectors and the null set where \(t'=-b\) fails,
continuity in \(f\) gives the inequality for every positive input.
Thus at each such order we may choose a different test. Integration
and the all-input bound give
\[
 T^-_{p,q}(L)\le T^{\rm ran}_{p,q}(L)\le\int_q^p B_r(L)\dd r.
\]

The relevant scalar constraint has a moving lower endpoint. Put
\[
 a(t)=1-e^{-t},\qquad
 C(r,t)=\max_{\substack{x>0\\x\ge a(t)}} J_r(x),\qquad
 -\sigma'(r)=C(r,\sigma(r)),\quad \sigma(p)=0.
\]
There is a unique solution on \([q,p]\). Indeed the uniform tail
estimates in Lemma~\ref{lem:B} and the availability of \(x=1\)
restrict every maximum to a fixed interval \([d,D]\) with \(0<d<1<D\).
On this interval \(J_r(x)\) is smooth jointly in \(r,x\) by
\eqref{eq:integral} and cancellation at 1. Moving the lower endpoint
\(\max(d,a(t))\) by at most the change in \(t\) and bounding
\(\partial_xJ_r\) on this compact set shows that \(C\) is continuous
and uniformly Lipschitz in \(t\). It is nonincreasing in \(t\).
In the variable \(p-r\) the speed lies between zero and \(B(r)\),
so the solution stays in \([0,I_{p,q}]\).

\begin{theorem}[Restriction to the heat flow]\label{thm:range}
Fix finite \(q<p<1\) and put \(K_{p,q}=\sigma(q)\). Then
\[
 \tau(p,q)<K_{p,q}\le I_{p,q},\qquad
 T^{\rm ran}_{p,q}(\LL_k)\le\frac{K_{p,q}}{1-(k-1)/n}
 \quad(1\le k\le n/2).
\]
As \(k/n\to0\),
\(T^{\rm ran}_{p,q}(\LL_k)=K_{p,q}+O_{p,q}(k/n)\).
For \(0\le q<p<1\) we have \(K_{p,q}=I_{p,q}\).
For each \(q<0\) there is a \(p_c(q)\in(q,1)\) such that
\(K_{p,q}=I_{p,q}\) exactly when \(q<p\le p_c(q)\).
\end{theorem}

\subsection{A pointwise estimate for a marked set}

Negative powers magnify small values. After a positive time a marked
value cannot be arbitrarily small compared with its completion
average \(Uu\). Write \(m=n-k+1\), \(\gamma=m/n\) and \(u=P_{k,t}f\).
For every \(f>0\), every \((k-1)\)-set \(A\) and \(z\notin A\),
\begin{equation}\label{eq:floor}
 u(A\cup\{z\})\ge a(\gamma t)(Uu)(A),
 \qquad (Uu)(A)=\frac1m\sum_{x\notin A}u(A\cup\{x\}).
\end{equation}
To see why the time is scaled by \(\gamma\), separate the exchanges
that move \(z\) from those that leave it in place.

By linearity take \(f=\ind_{\{T\}}\) for a fixed \(k\)-set \(T\).
The heat flow preserves a preference for a label in \(T\) over
one outside \(T\). The corresponding difference is initially
nonnegative everywhere and remains so by the exponentiated
identity \eqref{eq:grad}. Two labels both in \(T\), or both outside,
are interchangeable. Thus if \(z\in T\), the marked value dominates
the average. Suppose \(z\notin T\). On \((k-1)\)-sets avoiding \(z\)
put \(v(A)=u(A\cup\{z\})\), \(w(A)=(Uu)(A)\), and let \(L'\) sum
the transposition differences avoiding \(z\), still divided by \(n\).
Then
\[
 \partial_t v=-L'v+\gamma(w-v),\qquad
 \partial_t w\le -L'w .
\]
The \(m-1\) replacements of \(z\), together with its unchanged
choice, contribute \(m(w-v)/n\) to the first equation.
For the second, \(Uu=P_{k-1,t}Uf\) and
\(Uf(A)=\ind_{\{A\subseteq T\}}/m\).
By the same difference identity at rank \(k-1\), replacing a member
of \(A\) by \(z\) cannot increase \(w\), proving the second inequality
(trivial at rank zero). Hence \(v-a(\gamma t)w\) starts nonnegative
and its time derivative is at least
\(-(L'+\gamma I)(v-a(\gamma t)w)\). Positivity of the semigroup
and variation of constants prove \eqref{eq:floor}.

\subsection{Matching the differential bounds}

\begin{proof}[Proof of Theorem~\ref{thm:range} and the strict inequality in \eqref{eq:sep}]
For \(r<0\) we can replace \(B(r)\) by \(C(r,\gamma t)\) throughout
the conditioning argument of Proposition~\ref{prop:upper} for
\(u=P_{k,t}f\). The recursion needs only \eqref{eq:floor}.
After fixing any previously revealed members, the remaining \(N\)
sites have rank \(l\ge1\) with \(N-l+1=m\). Every completion still
contains the fixed members, so the same average and the same lower
bound apply to the restricted vector. Rescaling by a positive
constant preserves this property, even though the restricted vector
need not be a heat flow on the smaller slice.

Normalize \(h=u^r/\E u^r\) to have mean one under the uniform
law on this conditional slice. We claim that
\(h_z=\E[h\mid z\text{ present}]\) satisfies
\(h_z^{1/r}\ge a(\gamma t)\). This is automatic for \(h_z\le1\)
or \(t=0\). Otherwise average \eqref{eq:floor} raised to power \(r\)
over uniform \((l-1)\)-sets avoiding \(z\). The inequality reverses,
and convexity of \(x^r\) gives
\[
 h_z\le a(\gamma t)^r
 \left(\frac1m h_z+
   \left(1-\frac1m\right)\E[h\mid z\text{ absent}]\right)
 \le a(\gamma t)^r.
\]
Indeed a uniform completion includes \(z\) with probability \(1/m\)
and is uniform within each class. The identity
\(lm-N=(l-1)(N-l)\ge0\) gives \(1/m\le l/N\). The mixture thus
puts no more than the original weight on \(h_z>1\), so its mean
is at most 1. Taking the power \(1/r<0\) reverses the inequality
again. Applying Lemma~\ref{lem:B} to \(z\mapsto h_z\) now needs
only \(J_r(x)\) for \(x\ge a(\gamma t)\). This is the sole use of
the scalar bound at each step.

For \(r>0\) we have \(C(r,t)=B(r)\). In fact, for \(w>0\),
\(J_r(e^w)>J_r(e^{-w})\). Divide numerator and denominator in
\eqref{eq:J} by \(e^{rw/2}\). The denominator becomes even in \(w\),
and pairing \(v\) with \(1-v\) in the resulting integral
\eqref{eq:integral} gives the strict comparison. At \(r=0\) both
costs are \(1/2\). This also proves \(K_{p,q}=I_{p,q}\) when \(q\ge0\).

Consequently the quotient at time \(t\) for any nonconstant heat input
is at most
\[
 \frac nk\sum_{j=1}^k\frac{C(r,\gamma t)}{n-k+j}
 \le \gamma^{-1} C(r,\gamma t).
\]
Here \(n-k+j\ge m\). The schedule \(t(r)=\sigma(r)/\gamma\)
has speed \(C(r,\gamma t(r))/\gamma\), proving the finite bound.

Conversely let \(\eps=k/n\) and consider an admissible schedule with
\(t(q)\le I_{p,q}+1\). For input \(z>0\) on \(\{1\in S\}\) and 1
elsewhere the ratio of the output values at time \(t=t(r)\) is
\[
 1+\frac{(z-1)e^{-t}}{1+\eps(1-e^{-t})(z-1)} .
\]
It increases strictly with \(z\) from
\((1-\eps)a(t)/(1-\eps a(t))\le a(t)\) to
\(1+e^{-t}/(\eps a(t))\), with upper endpoint \(+\infty\)
at \(t=0\). Since \(e^{-t}\ge e^{-I_{p,q}-1}\), the upper endpoint
exceeds \(D\) uniformly for small \(\eps\). On the common set of
full measure we can therefore test any maximizer of \(C(r,t)\)
by approximation, including the perturbation limit at 1. The square
comparison following \eqref{eq:lower} holds throughout \([d,D]\),
uniformly up to order zero. No measurable choice of a maximizer is
required. We obtain
\[
 b(r)\ge C(r,t(r))-O_{p,q}(\eps)\quad\text{almost everywhere}.
\]
If \(t(q)<\sigma(q)\), let \(r_0\) be the first meeting point to
the right, possibly \(p\). Until \(r_0\), monotonicity in time gives
\(b(r)\ge C(r,\sigma(r))-C_{p,q}\eps\) almost everywhere.
Integration back from \(r_0\) gives
\(t(q)\ge K_{p,q}-(p-q)C_{p,q}\eps\). Longer schedules with
\(t(q)>I_{p,q}+1\) already suffice for this lower bound.

\paragraph{Strictness.}
If the orders are conjugate, then \(C(r,\sigma(r))>J_r(1)\)
for \(r\ne0\) by \eqref{eq:expand}, since \(a(\sigma(r))<1\).
The integral of \(J_r(1)\) is \(\tau\). Otherwise use the contact
\(z=x_*\) from Lemma~\ref{lem:scalar} and set
\(x(r)=1+(z-1)e^{-\sigma(r)}\). This lies strictly above the
cutoff. Since \(\partial_r\Psi_r=-W_r J_r\) and
\((x-1)\partial_x\Psi_r=W_r\),
\begin{equation}\label{eq:path}
 \frac{\mathrm d}{\mathrm dr}\Psi_r(x(r))
   =W_r(x(r))\big(C(r,\sigma(r))-J_r(x(r))\big)\ge0 .
\end{equation}
Its integral is \(\Delta_{\exp(-K_{p,q})}(z)\), so
\(K_{p,q}\ge\tau\) by strict decrease in the correlation.
In case of equality the continuous nonnegative derivative in
\eqref{eq:path} must vanish everywhere. Since \(x(r)\ne1\) and
\(x(r)-a(\sigma(r))=ze^{-\sigma(r)}>0\), we would have
\(\Psi_r(x(r))=C_*\), with \(x(r)\) an interior maximizer, hence
\(\partial_xJ_r(x(r))=0\). Only the level curve of \(\Psi\) needs
to be continued. On the chosen side of 1 the equation
\(\Psi_r(x)=C_*>0\) defines a unique real-analytic branch \(x=x(r)\)
since \(\partial_x\Psi_r(x)\ne0\). It extends to order zero.
On the right, \(\Psi_r\) tends to
infinity with \(x\) for every \(r<1\). On the left, its limit at
\(x=0\) is infinite for \(r\le0\) and is \(1/r-1\) for \(0<r<1\),
increasing as \(r\) decreases to zero. Analyticity across \(r=0\)
follows from the exponential series. Thus the identity
\(\partial_xJ_r(x(r))=0\) continues to zero, contradicting the
strict derivative signs for \(J_0\) in Lemma~\ref{lem:B}.

\paragraph{The cutoff for negative orders.}
Write \(x_+(r)\) for the largest maximizer of \(J_r\).
There is equality \(K_{p,q}=I_{p,q}\) if and only if
\[
 1-\exp\!\left(-\int_r^p B(v)\dd v\right)\le x_+(r)
 \qquad(q\le r\le p).
\]
Indeed equality of the integrals forces equality of the continuous
integrands, and conversely the displayed condition makes
\(\int_r^p B(v)\dd v\) solve the defining equation for \(\sigma\).
For fixed \(q<0\), this condition holds for \(p\) close to \(q\)
by the common lower bound on maximizers in Lemma~\ref{lem:B}.
For \(p\) near 1 it fails already at \(r=q\). Indeed the pairing
argument above reverses for \(q<0\), so \(x_+(q)<1\) by
\eqref{eq:localcost}, whereas \(\int_q^p B\) diverges by the
spectral lower bound.
Decreasing \(p\) shortens the interval and lowers the cutoff.
At the supremum \(p_c\), fix \(r<p_c\) and pass to the limit in
the integral. At \(r=p_c\) the cutoff is zero. This proves the
assertion without any continuity assumption on \(x_+\).
\end{proof}

\clearpage
\section{Equality at finite size}\label{sec:finite}

Suppose the two infima coincide above the spectral time. An
extremizer for the endpoint comparison forces every minimizing
sequence of schedules to follow the same limiting curve of means.
This gives a backward heat equation without requiring an optimal
speed. Analytic continuation will rule out the resulting identity.

\begin{theorem}[Equality criteria]\label{thm:finite}
Let \(L\) be an irreducible reversible generator on a finite space
with at least two states and spectral gap \(\lambda\). For finite
\(q<p<1\), put \(t_{\rm sp}(r)=(2\lambda)^{-1}\log((1-r)/(1-p))\).
Then
\begin{align*}
 T^-_{p,q}(L)=T^{\rm ran}_{p,q}(L)
 &\quad\Longleftrightarrow\quad
 t_{\rm sp}\text{ is admissible on heat trajectories},\\
 T^-_{p,q}(L)=\int_q^p B_r(L)\dd r
 &\quad\Longleftrightarrow\quad
 B_r(L)=\frac1{2\lambda(1-r)}\quad(q\le r\le p).
\end{align*}
Either equality forces \(T^-_{p,q}(L)=t_{\rm sp}(q)\).

The following conditions on \(L\) are equivalent.
\begin{enumerate}
\item \(\pi F^3=0\) for every \(F\) with \(LF=\lambda F\).
\item For some \(0<\eta<1\), whenever \(-\eta<q<p<\eta\),
\[
 T^-_{p,q}(L)=T^{\rm ran}_{p,q}(L)=\int_q^p B_r(L)\dd r=t_{\rm sp}(q).
\]
\item \(T^-_{p,q}(L)=t_{\rm sp}(q)\) for some nonconjugate pair.
\item \(T^-_{p,q}(L)=T^{\rm ran}_{p,q}(L)\) for some pair.
\end{enumerate}
In particular on every slice with \(1\le k<n/2\) the heat-flow
bound is strict for every pair, and the spectral lower bound is
strict off conjugacy.
\end{theorem}

\begin{proof}
A perturbation in a first eigenfunction gives
\[
 B_r(L)\ge\frac1{2\lambda(1-r)},\qquad
 T^-_{p,q}(L)\ge t_0:=\frac1{2\lambda}\log\frac{1-q}{1-p}.
\]
For the first bound use the quadratic terms of \eqref{eq:deriv}
and for the second use the expansion in Lemma~\ref{lem:rare}.
The costs are locally bounded for \(r<1\). For \(r\ne0\) put
\(s=1/r\). The inequality
\[
 Q_s(x,y)\ge 4s(s-1)(\sqrt x-\sqrt y)^2
\]
follows by writing \(w=\frac12\log(x/y)\), dividing by
\(2\sqrt{xy}\), and comparing the series of
\(\cosh((2s-1)w)-\cosh w\) and \(4s(s-1)(\cosh w-1)\).
Indeed \((1+4s(s-1))^j-1\ge4js(s-1)\) for \(j\ge1\), and
\(r^2s(s-1)=1-r\). For a density \(h\le1/\min_i\pi(i)\),
\(\Ent(h)\le C_\pi\Var(\sqrt h)\), since
\(\psi(h)\le C_\pi(\sqrt h-1)^2\) on its bounded range and
\(\pi(\sqrt h-1)^2=2(1-\pi\sqrt h)\le2\Var(\sqrt h)\).
Poincar\'e's inequality gives the claimed bound, using the logarithmic
estimate of Proposition~\ref{prop:upper} with gap \(\lambda\) at
zero. The costs are lower
semicontinuous as suprema of continuous functions of \(r\). Thus
equality in the spectral bound on the costs almost everywhere implies
equality everywhere.

At any finite \(t\) the preimage of \(1+zF\) for a gap eigenfunction
\(F\) is \(1+ze^{\lambda t}F\), positive for sufficiently small
\(|z|\). Testing on the common set of full measure gives
\(b(r)\ge b_{\rm sp}(r):=1/[2\lambda(1-r)]\) almost everywhere.
If \(T^{\rm ran}_{p,q}(L)=t_0\), any minimizing sequence satisfies
\[
 0\le t_j(r)-t_{\rm sp}(r)\le t_j(q)-t_0\longrightarrow0
\]
by integration of \(b_j-b_{\rm sp}\). Monotonicity passes to the
limit for each input, so the smooth spectral schedule is admissible.
If the integral equals the endpoint time, the intervening infimum
must equal it too. The spectral bounds and lower semicontinuity
therefore reduce both equivalences to excluding
\[
 T:=T^-_{p,q}(L)=T^{\rm ran}_{p,q}(L)>t_0 .
\]

For positive times increasing to \(T\), violating inputs normalized
to mean one have a subsequence converging to \(f\ge0\) by compactness.
The kernel at \(T>0\) is strictly positive, and \(M_p\) extends
continuously to the boundary with value zero there if \(p\le0\).
The violations and admissibility at \(T\) give opposite inequalities
in the limit, hence \(M_q(H_T f)=M_p(f)>0\). The limit cannot be
constant. For centered \(v\to0\),
\[
 M_q(H_t(1+v))-M_p(1+v)
 \ge \tfrac12\big(1-p-(1-q)e^{-2\lambda t}\big)\pi v^2
      +o(\pi v^2)
\]
uniformly near \(T\), by finite dimensionality and the spectral gap.
The quadratic coefficient stays strictly positive since \(T>t_0\).

In fact \(f>0\). If \(p\le0\) this follows from \(M_p(f)>0\).
For \(0<p<1\), raising a zero entry to \(\eps\) increases \(M_p(f)\)
by order \(\eps^p\) but changes \(M_q(H_T f)\) by only \(O(\eps)\).
Admissibility extends by continuity to all such boundary tests.

Rescale \(f\) so the common power mean is 1 and put \(u(t)=H_t f\).
Strict Jensen gives \(\pi f>1\). Let \(t_j\) be admissible schedules with
\(t_j(q)\to T\). For each \(r\in[q,p]\),
\[
 1\le M_r(u(t_j(r)))\le M_q(u(t_j(q)))\longrightarrow 1.
\]
For fixed \(r\), the times \(0\le t_j(r)\le t_j(q)\) are bounded
and every cluster point gives mean one. Invertibility preserves
nonconstancy, so \eqref{eq:deriv} gives strict increase in time.
Hence the entire sequence converges to the unique such \(t(r)\),
with \(t(p)=0\) and \(t(q)=T\). Uniqueness on the compact rectangle
gives continuity, and strict increase of the mean in its order makes
\(t(r)\) strictly decreasing. Passing to the limit for any \(g>0\)
gives \(M_r(H_{t(r)}g)\ge M_p(g)\), with equality at \(g=f\).
The gradient of \(M_r\) at a vector of \(r\)-mean 1 in the stationary
inner product is its \((r-1)\)-st power, also at order zero.
Differentiating at this interior minimum and using reversibility gives
\(H_{t(r)}u(t(r))^{r-1}=f^{p-1}\). With \(r(t)\) the inverse of
\(t(r)\) we obtain
\begin{equation}\label{eq:backward}
 u(t)^{r(t)-1}=\exp(tL)\,f^{p-1}\qquad(0<t<T).
\end{equation}

The minimum of \(u(t)\) increases strictly to \(\pi f\), since
\(H_t\) is strictly positive for \(t>0\) and invertibility preserves
nonconstancy. At \(T\) the minimum is strictly below the \(q\)-mean
1, so it reaches 1 at a finite time \(t_*>T\).
For \(0<t<t_*\) there is a unique order \(r(t)<1\) giving mean 1,
as the mean tends to the minimum when the order tends to
\(-\infty\). The continuation of the inverse schedule is real
analytic by the implicit function theorem, since \(\log M_r(u)\)
is analytic across zero and has strictly positive order derivative
by \eqref{eq:deriv} and its zero-order limit. Thus \eqref{eq:backward}
continues up to \(t_*\) from below.

As \(t\uparrow t_*\), \(r(t)\to-\infty\), since at \(t_*\)
every finite-order mean exceeds 1. For a state \(j\) with
\(u_j(t_*)>1\) the contribution of \(j\) tends to zero. Thus
\[
 1=\pi u(t)^{r(t)}\le o(1)+(1-\pi_j)(\min u(t))^{r(t)}.
\]
The last power is at least \(1+c\) near \(t_*\). A finite minimum
of smooth coordinates is locally Lipschitz, so
\(-\log\min u(t)=O(t_*-t)\) and \(-r(t)\ge c'/(t_*-t)\).
The \(j\)-th component on the left of \eqref{eq:backward} is then
\(O(e^{-c''/(t_*-t)})\). Every Taylor coefficient of the analytic
right side in that component must vanish at \(t_*\), contradicting
its value \(f_j^{p-1}>0\) at zero.

\paragraph{The cubic obstruction.}
Conditions 3 and 4 each imply 1. Indeed for a gap eigenfunction
\(F\), the coefficient of \(z^3\) in
\(M_q(H_{t_{\rm sp}(q)}(1+zF))-M_p(1+zF)\) is
\[
 \tfrac16(1-p)\big[(2-q)\rho_0-(2-p)\big]\,\pi F^3 .
\]
The lower terms vanish and the bracket is nonzero off conjugacy by
Lemma~\ref{lem:scalar}. Testing both signs of \(z\) proves necessity
in 3. For 4, let
\(F\ne0\). At \(1+zF\) and \(r\ne0\) the quotient in
\eqref{eq:cost} is
\begin{equation}\label{eq:cubic}
 \frac1{2\lambda(1-r)}
 \left(1+\frac{rz}{6}\frac{\pi F^3}{\pi F^2}+O_{r,F}(z^2)\right).
\end{equation}
Indeed, after factoring out the quadratic terms, the linear
coefficients in the entropy and energy are respectively
\(2r/3-1\) and \((r-2)/2\), each times \(\pi F^3/\pi F^2\).
Their difference gives \eqref{eq:cubic}. If \(\pi F^3\ne0\), one
sign of \(z\) beats the spectral value near 1 at each nonzero
order. Such inputs belong to the positive heat range at every
fixed finite time by invertibility and continuity of the inverse
at 1. Thus \(t_{\rm sp}\) cannot be admissible. On the slice take
\(F=\ind_{\{1\in S\}}-\eps\), \(\eps=k/n\). The moment ratio
in \eqref{eq:cubic} is \(1-2\eps\), proving the strict assertions.

\paragraph{Why the obstruction suffices near zero.}
Passing to densities exposes a fourth-order gain that grows with
\(s(s-1)\) and compensates for the possible loss at the modified
endpoint. For \(s>1\) put \(\Phi_s=Q_s/[s(s-1)]\), and put
\(\Phi_1(x,y)=(x-y)\log(x/y)\), the continuous limit.
Let \(D_s(h)\) be the sum of \(\Phi_s(h(x),h(y))\) over ordered
pairs \(x\ne y\) with weights \(\pi(x)(-L_{xy})/2\).
We now use the symmetric choice of parameter for \(r<1,\ r\ne0\),
\[
 s=\max(1/r,1-1/r),\qquad s(s-1)=(1-r)/r^2 .
\]
By \(Q_s=Q_{1-s}\) and the change of density in Lemma~\ref{lem:B},
\((1-r)B_r(L)\) is the best coefficient bounding \(\Ent(h)\) by
a multiple of \(D_s(h)\). As \(r\to0\) the parameter \(s\) diverges.

Suppose 1 holds. For a positive density \(h=1+z\), put
\(\|z\|^2=\pi z^2\). We claim
\[
 D_1(h)-2\lambda\Ent(h)\ge -C_L\|z\|^4.
\]
Near 1, write \(z=F+w\) with \(F\) its orthogonal projection onto
the gap eigenspace. The quadratic term is \(\ip{w}{(L-\lambda I)w}\),
which dominates \(c_L\|w\|^2\) on the centered complement.
The cubic term on \(F\) alone is \(-\lambda\pi F^3/6=0\).
Thus the whole cubic term is \(O_L(\|z\|^2\|w\|)\), which gives
the claim by completing the square. Away from 1 use \(D_1\ge0\)
and boundedness of the entropy.

Write \(\omega=s(s-1)\). In the hyperbolic cosine series above
the coefficient of each even power after division by \(\omega\)
is proportional to \(((1+4\omega)^j-1)/\omega\) for some \(j\ge1\).
After subtracting the value at zero, only positive powers of
\(\omega\) with nonnegative coefficients remain. Comparing each
with its value at \(\omega=2\) gives, for \(s\ge2\),
\[
 \Phi_s-\Phi_1\ge \tfrac12\omega(\Phi_2-\Phi_1).
\]
For \(0<x,y\le M=1/\min_i\pi(i)\),
\(\Phi_2-\Phi_1\ge (x-y)^4/(6M^3)\). In fact after division
by \((x-y)^2\) the difference is the average of \(1/t\) at the
endpoints minus its integral average between them. The function
\(1/t-t^2/M^3\) is convex, and the same difference for \(t^2/M^3\)
is \((x-y)^2/(6M^3)\). By connectedness the edge sum of fourth
powers dominates \(c_L\|z\|^4\) on centered vectors by compactness
of the unit sphere. This proves \(D_s(h)\ge2\lambda\Ent(h)\)
for all large enough \(s\), uniformly in \(h\).
At zero the logarithmic Poincar\'e argument of
Proposition~\ref{prop:upper} gives \(B_0(L)=1/(2\lambda)\).
A single sufficiently small \(\eta\) makes \(s\) large for both
signs of \(r\). This proves 2, hence 4 and, with \(q=0<p<\eta\), 3.
\end{proof}

\section{Power-entropy costs at positive density}\label{sec:dense}

Write \(A_r(\theta)=B_r(I-\Pi)\) for the law
\((\theta,1-\theta)\). To include the modified log-Sobolev
inequality, normalize the costs by
\[
 \widehat B_r(L)=(1-r)B_r(L)\quad(r<1),\qquad
 \widehat B_1(L)=\sup_{h>0,\ h\ {\rm nonconstant}}
             \frac{\Ent_\pi(h)}{\EE_L(h,\log h)} .
\]
Write \(\widehat A_r(\theta)\) for the corresponding binary costs.
A test on membership of one label gives the lower bound below.

\begin{theorem}[Comparison with a membership bit]\label{thm:dense}
Fix \(0<\delta<1/2\). For \(\delta\le\theta=k/n\le1-\delta\),
uniformly over all real \(r\le1\),
\begin{equation}\label{eq:dense}
 0\le \widehat B_r(\LL_k)-\widehat A_r(\theta)
      \le C_\delta\frac{\log n}{n}.
\end{equation}
Over the full range of ranks we have
\begin{equation}\label{eq:allranks}
 \sup_{\substack{1\le k<n\\ r\le1}}
 \left|\widehat B_r(\LL_k)-\widehat A_r(k/n)\right|
 =O\!\left(\frac{\log\log n}{(\log n)^2}\right)\qquad(n\to\infty).
\end{equation}
For fixed finite \(q<p<1\), \eqref{eq:dense} gives an error of
\(O_{\delta,p,q}(\log n/n)\) also for the unnormalized costs
on \([q,p]\) and their integrals.
In particular, with \(t_0=\frac12\log((1-q)/(1-p))\),
\begin{equation}\label{eq:half}
 t_0\le T^-_{p,q}(\LL_k)\le\int_q^p B_r(\LL_k)\dd r
 \le t_0+C_{\delta,p,q}\left((\theta-1/2)^2+\frac{\log n}{n}\right).
\end{equation}
\end{theorem}

\subsection{The binary constant}

There are two scales in the proof. To obtain \eqref{eq:dense} we
keep the excess in the binary inequality and use it to pay for a
covariance term. To reach densities tending to zero we instead
track the cost of truncating the log odds. A different truncation,
this time of the likelihood ratio of a marked member, handles the
smallest ranks.

The case \(r=0\) in \eqref{eq:dense} follows from the gap-one
calculation in Proposition~\ref{prop:upper}. For \(r<1,\ r\ne0\)
we use \(s,\Phi_s,D_s\) from the proof of Theorem~\ref{thm:finite}.
At \(r=1\) use \(s=1\), so \(D_1(h)=\EE_L(h,\log h)\).
Thus \(\widehat B_r\) is the optimal coefficient for entropy
relative to \(D_s\) in both cases. We work uniformly for
\(1\le s<\infty\).
For \(a,b\in(0,1)\) define
\[
 d(a,b)=a\log\frac ab+(1-a)\log\frac{1-a}{1-b},\qquad
 F_s(a,b)=\Phi_s(a(1-b),b(1-a)).
\]
In this section \(F_s\) has two arguments. A binary law of mass
\(b\) tilted to mass \(a\) has entropy \(d(a,b)\) and normalized
energy \(F_s(a,b)\). Write
\[
 g_s(b)=\min_{0<a<1} \frac{F_s(a,b)}{d(a,b)},\qquad
 \widehat A_r(b)=\frac1{g_s(b)},
\]
with the diagonal ratio defined as 2.

For all \(s\ge1\) we have \(\Phi_s\ge\Phi_1\). Indeed the series
in the proof of Theorem~\ref{thm:finite}, divided by \(s(s-1)\),
has coefficients nondecreasing in \(s\) since
\((2s-1)^2=1+4s(s-1)\). In particular
\(F_s(a,b)\ge F_1(a,b)=d(a,b)+d(b,a)\), so \(1\le g_s(b)\le2\).
For \(x,y>0\) with \(x+y\le1\) we shall use the growth bound
\begin{equation}\label{eq:growth}
 \Phi_s(x,y)\ge c(x-y)^2\exp(c s|x-y|),\qquad s\ge1,
\end{equation}
with an absolute \(c>0\). Take \(x\ge y\) and
\(w=\log(x/y)\ge2(x-y)/(x+y)\). For \(1\le s\le2\) the bound
follows from \(\Phi_1\). For \(s\ge2\) put \(u=(s-1)w\).
The numerator \(x(e^u-1)+y(e^{-u}-1)\) is at least
\(x(e^u-1-u)\ge c x u^2 e^{u/2}\), by restricting the integral
remainder \(u^2\int_0^1(1-v)e^{vu}\dd v\) to \(1/2\le v\le3/4\).
Since \(x\ge(x+y)/2\) and \(x+y\le1\), division by \(s(s-1)\)
gives \eqref{eq:growth}.

\begin{lemma}\label{lem:profile}
On each compact subinterval of \((0,1)\), \(g_s,1/g_s\) have
bounded first and second derivatives, uniformly for \(s\ge1\).
Also \(g_s(1/2)=2\). The minimizing \(a_*=a_*(s,b)\) is unique.
For \(b\) in such an interval, \(0<a<1\) and \(s\ge1\),
\begin{equation}\label{eq:deficit}
 F_s(a,b)-g_s(b)d(a,b)\ge c(a-b)^2(a-a_*)^2
\end{equation}
with \(c>0\) depending only on the interval.
\end{lemma}
\begin{proof}
For fixed \(s,b\) the quotient diverges at both ends and extends
smoothly across \(a=b\). To count the possible points of tangency,
we express the curvature ratio in the log-odds difference
\(y=\log(a/(1-a))-\log(b/(1-b))\). Differentiation gives
\[
 \frac{\partial_a^2 F_s(a,b)}{\partial_a^2 d(a,b)}
 =(1-b+be^y)(e^{(s-1)y}+e^{-sy}).
\]
This is strictly convex in \(y\), with value 2 and slope \(2b-1\)
at 0. If \(b=1/2\), then \(\partial_a^2(F_s-2d)\) is positive
off the diagonal and vanishes quadratically there. Integrating
twice and dividing by \(d\) gives a unique nondegenerate minimum
at \(a=b\). Otherwise the slope of \(F_s/d\) at the diagonal is
\((2b-1)/(3b(1-b))\), by the same two integrations. Hence the
minimum is below 2. Now \(F_s-g_s(b)d\) has stationary zeros at the
diagonal and a minimizer. Its second derivative has at most two
zeros, both needed strictly between these points by Rolle's theorem.
This gives uniqueness and nondegeneracy as in Lemma~\ref{lem:scalar}.
For bounded \(1\le s\le S\), the bound with \(F_1\) makes the
divergence uniform, and \(\Phi_s\) extends smoothly through \(s=1\).
Uniqueness and compactness give continuity of the minimizer.
Applying the implicit function theorem to the derivative of the
extended quotient gives the derivative bounds. The quotient exceeds
its minimum by at least \(c(a-a_*)^2\), by Taylor's formula near
the minimum and compactness elsewhere. Since
\(\partial_a^2 d=1/[a(1-a)]\ge4\), this proves \eqref{eq:deficit}.

For \(s\to\infty\) put \(a=b+z/s\). The upper bound
\(d(a,b)\le(a-b)^2/[b(1-b)]\) and \eqref{eq:growth} confine every
minimizing \(z\) to a bounded interval since \(g_s\le2\).
The quotient in these variables
is smooth in \(z,b,1/s\) through \(1/s=0\). Indeed, write each
function as its integral second-order remainder at \(b\), cancel
\((a-b)^2\), and use the displayed formula with \(a=b+vz/s\),
\(0\le v\le1\). Then \(sy\) extends smoothly with value
\(vz/[b(1-b)]\). The limiting quotient is
\[
  4\int_0^1(1-v)\cosh\!\left(\frac{vz}{b(1-b)}\right)\dd v .
\]
Its unique minimum is at zero, with second derivative
\(1/[3b^2(1-b)^2]\). Compactness and
the implicit function theorem again give the uniform derivative
bounds. On any fixed bounded \(z\)-interval containing the
minimizers in its interior the excess of the quotient over its
minimum is at least \(c(z-z_*)^2\) for large \(s\), with
\(z_*=s(a_*-b)\), by the same nondegeneracy argument.
Outside a sufficiently large interval \eqref{eq:growth} and
\(d(a,b)\le(a-b)^2/[b(1-b)]\) bound the excess below by 1.
Since \((z-z_*)^2=s^2(a-a_*)^2\) and \(|a-a_*|\le1\), these
two bounds prove \eqref{eq:deficit} also for unbounded \(s\).
\end{proof}

\subsection{The local comparison}

Consider a slice with \(m\) sites and density \(\alpha\in(0,1)\).
Write \(\mu\) for its uniform law. Throughout this comparison a
density means \(h>0\) with \(\mu h=1\), and \(\nu=h\mu\).
For the occupation indicators \(\eta_i\) write
\[
 a_i=\nu\eta_i,\quad C_{ij}=\operatorname{Cov}_\nu(\eta_i,\eta_j),
 \quad v_j=a_j(1-a_j),\quad V=\sum_i(a_i-\alpha)^2.
\]
Both occupations are possible, so \(0<a_j<1\) and \(v_j>0\).
The fixed total gives \(\sum_i C_{ij}=0\). The quantity
\[
 R=\frac1m\sum_j\sum_{i\ne j}
       \frac{(C_{ij}+v_j/(m-1))^2}{v_j}
\]
measures the part of the regression on one occupation left after
accounting for the fixed total. Let
\[
 D=\frac1{2m}\sum_{i<j}\mu\Phi_s(h,h\circ S_{ij})
\]
be the normalized energy, with \(S_{ij}\) here acting on sets.

\begin{lemma}\label{lem:local}
We have \(V\le C D\) for all densities. On any compact subinterval
of \(0<\alpha<1\),
\begin{equation}\label{eq:local}
 g_s(\alpha)\sum_i d(a_i,\alpha)
       \le D+C(V/m+R).
\end{equation}
The constants are uniform for \(s\ge1\).
\end{lemma}

\begin{proof}
To retain the one-site constant under the tilt, we pair each
configuration with occupations \(1,0\) with its swap before applying
Jensen's inequality. Write
\(X_{ij}=\nu(\eta_i=1,\eta_j=0)=a_i(1-a_j)-C_{ij}\).
The two orientations cancel the factor \(1/2\), so convexity and
homogeneity give
\[
 mD\ge\sum_{i<j}\Phi_s(X_{ij},X_{ji}).
\]
Since \(X_{ij}+X_{ji}\le1\), \(X_{ij}-X_{ji}=a_i-a_j\) and
\(\sum_{i<j}(a_i-a_j)^2=mV\), \eqref{eq:growth} proves the first
claim.

We compare each pair with independent bits by a supporting plane.
To keep its coefficients under control, we clip the \(a_i\)'s to
auxiliary values \(b_i\) in a common closed
interval in \((0,1)\), specified below. Write
\(\beta=m^{-1}\sum b_i\), \(V_b=\sum(b_i-\beta)^2\) and
\(\ell(x)=\log(x/(1-x))\). We will always have \(b_i\) in a
fixed compact subinterval and
\(s|\ell(b_i)-\ell(b_j)|\le C\).
By homogeneity the supporting plane of \(\Phi_s\) at
\((b_i(1-b_j),b_j(1-b_i))\) is a linear form with coefficients
\(P(w),P(-w)\), where
\[
 w=\ell(b_i)-\ell(b_j),\qquad
 P(w)=\frac{s e^{(s-1)w}+(1-s)e^{-sw}-1}{s(s-1)} .
\]
At \(s=1\) the limit is \(P(w)=1+w-e^{-w}\). In either case
\(P(0)=0\) and \(P'(w)=e^{(s-1)w}+e^{-sw}>0\).
When \(b_i>b_j\), clipping gives \(a_i\ge b_i\) and \(a_j\le b_j\).
Hence evaluating the form at
\((a_i(1-a_j),a_j(1-a_i))\) only increases it, with the same
conclusion in the other order or at equality. Thus
\begin{equation}\label{eq:tangent}
 \Phi_s(X_{ij},X_{ji})\ge F_s(b_i,b_j)
       -C_{ij}K(w)+E_{ij},
\end{equation}
where \(K(w)=P(w)+P(-w)\) and \(E_{ij}\ge0\) is the difference
between \(\Phi_s\) and its supporting form at \((X_{ij},X_{ji})\).

Two facts let us sum these inequalities without losing the binary
constant. First put \(U(x)=x^s(1-x)^{1-s}\), \(Z(x)=U(1-x)\),
and use bars for averages over \(b_i\). Multiplying out for \(s>1\)
gives
\begin{align*}
 &\sum_{i<j}F_s(b_i,b_j)-m\sum_i F_s(b_i,\beta)\\
 &\qquad=\frac{m^2}{s(s-1)}
       \big(\overline U-U(\beta)\big)\big(\overline Z-Z(\beta)\big)
       \ge0
\end{align*}
by convexity of the two perspectives. The inequality extends to
\(s=1\) by continuity. In the resulting one-site sum we retain
half the excess over the best binary inequality. Put
\[
 G_s(a,b)=\tfrac12\big(F_s(a,b)+g_s(b)d(a,b)\big).
\]
By \eqref{eq:deficit} with \(a_*=a_*(s,\beta)\),
\begin{align*}
 m\sum_i \big(F_s(b_i,\beta)-G_s(b_i,\beta)\big)
 &\ge c m\sum_i (b_i-\beta)^2(b_i-a_*)^2\\
 &\ge c V_b^2,
\end{align*}
since \(\sum_i (b_i-\beta)(b_i-a_*)=V_b\). This last cancellation
uses the fixed mean. It provides a remainder even when the product
of the two Jensen deficits gives none.

Second, write the covariance sum as half the sum over ordered
pairs. We can include the diagonal because
\(K(0)=0\). The zero row and column sums allow us to subtract
\(K(\ell(b_i)-\ell(\beta))+K(\ell(\beta)-\ell(b_j))\).
The remaining kernel is bounded in absolute value by
\(C|b_i-\beta|\,|b_j-\beta|\) by two integrations, since
\[
 K''(w)=2\big((s-1)\cosh((s-1)w)-s\cosh(sw)\big)
\]
is bounded when \(s|w|\) is bounded, by differentiating
\(t\cosh(tw)\) for \(s-1\le t\le s\).
The diagonal and the off-diagonal part \(-v_j/(m-1)\) cost at most
\(CV_b\). The remaining matrix has sum of squares at most \(mR\)
since \(v_j\le1\). Cauchy--Schwarz bounds its contribution by
\(CV_b\sqrt{mR}\le cV_b^2/2+C'mR\). The first term is absorbed by
the binary remainder. Dividing by \(m\) and using \(V_b\le V\)
since clipping contracts pairwise distances gives
\begin{equation}\label{eq:absorb}
 D+C(V/m+R)\ge\sum_i G_s(b_i,\beta)+\frac1m\sum_{i<j}E_{ij}.
\end{equation}

\paragraph{Choosing the clipping interval.}
Let \(J=\{i:b_i\ne a_i\}\) and
\(W=\sum_{i\in J}(a_i-\alpha)^2\). The interval will contain
\(\alpha\), with \(\beta\) in a fixed compact subinterval of
\((0,1)\) depending only on the allowed densities. We use
\begin{align}
 \sum_i G_s(b_i,\beta)
 &\ge g_s(\alpha)\sum_i d(a_i,\alpha)
    +\sum_{i\in J}G_s(b_i,\beta)\notag\\
 &\hspace{18mm}-C_0\big(W+|\alpha-\beta|V\big).
 \label{eq:clipping}
\end{align}
Indeed on \(i\notin J\) use \(G_s\ge g_s(\beta)d\).
The identity
\(\sum_i d(b_i,\beta)=\sum_i d(b_i,\alpha)-m d(\beta,\alpha)\)
and the estimates
\[
 m(\alpha-\beta)^2\le W,\qquad
 \sum_{i\in J}(b_i-\beta)^2\le2W+2m(\alpha-\beta)^2\le4W
\]
bound the change of reference mass and the discarded divergences
by \(O(W)\). Indeed \(d(a,b)\le(a-b)^2/[b(1-b)]\) requires only the
second argument to stay in a fixed interior interval. Replacing
\(g_s(\beta)\) by \(g_s(\alpha)\) costs at most
\(C|\alpha-\beta|V\) by Lemma~\ref{lem:profile}. Thus \(C_0\) is
independent of the clipping thresholds.

For \(s\) in any fixed bounded range clip to
\([\eta,1-\eta]\) for small fixed \(\eta>0\).
Then \(|\beta-\alpha|\le\eta |J|/m\) and \(W\le |J|\).
As \(V\le m\), the error per clipped site is at most
\(C_0(1+\eta)\). At either clipped endpoint
\(G_s(b_i,\beta)\ge F_1(b_i,\beta)/2\) tends uniformly to infinity
as \(\eta\downarrow0\), covering this error.

For large \(s\) the tangent must be taken closer to the diagonal.
By \eqref{eq:growth} and Cauchy--Schwarz,
\[
 D\ge \frac{c s^2}{m}\sum_{i<j}(a_i-a_j)^4
     \ge c' s^2 V^2/m.
\]
As the left side of \eqref{eq:local} is at most \(C V\), we may
assume \(V/m\le M/s^2\) for a fixed \(M\).
For \(L\ge1\) with \(L^2\ge2M\), consider clipping to
\([\alpha-L/s,\alpha+L/s]\) whenever this lies in a fixed compact
interior interval about the allowed densities. We keep \(L\) free
until the two estimates below have been compared. Then
\[
 |\beta-\alpha|\le m^{-1}\sum_{i\in J}|a_i-\alpha|
 \le s W/(mL)\le M/(Ls).
\]
In particular \(|\beta-\alpha|V\le MW/(sL)\), so the error in
\eqref{eq:clipping} is at most \(C_1W\) with \(C_1=C_0(1+M)\)
independent of \(L\). For \(i\in J\), \(L^2\ge2M\) gives
\(|b_i-\beta|\ge L/(2s)\). By \eqref{eq:growth},
\(G_s(b_i,\beta)\ge c L^2 e^{cL}/s^2\).
For fixed \(H\) and sufficiently large \(L\), this pays
\(C_1(a_i-\alpha)^2\) whenever \(|a_i-\alpha|\le 2H L/s\).

For \(d_{ij}=|a_i-a_j|\ge H L/s\) we claim
\(E_{ij}\ge 8 C_1 d_{ij}^2\).
Indeed \(s|w|\le C L\), so the coefficients of the tangent have
magnitude at most \(C e^{C L}/s\). Their sum is nonpositive
by testing the supporting form at \((1,1)\). The form evaluated
at \((X_{ij},X_{ji})\) is therefore at most \(C e^{C L}d_{ij}/s\).
By \eqref{eq:growth} we thus have
\[
 E_{ij}/d_{ij}^2\ge c e^{cHL}-C e^{CL}/(HL).
\]
With the density range, \(M\) and \(C_1\) fixed, choose \(H\)
so that \(cH>C\). One \(L\) now suffices for the shift estimate,
the moderately distant sites and this last lower bound. Only then
fix the threshold for \(s\) that keeps the interval in the interior,
and finally \(\eta\) for the remaining bounded range.
For \(|a_i-\alpha|>2H L/s\), the average of the \(d_{ij}\) over
all \(j\) is at least \(|a_i-\alpha|\). Removing terms below
\(H L/s\) leaves at least half this amount, so
\[
 \frac1m\sum_{j:\,d_{ij}\ge H L/s}d_{ij}^2
       \ge \tfrac14(a_i-\alpha)^2.
\]
Each unordered pair is charged at most twice. Thus the factor
\(8\) in the estimate for \(E_{ij}\) covers both this multiplicity
and the factor \(1/4\). The last term of \eqref{eq:absorb} pays the
remaining error in \eqref{eq:clipping}, proving \eqref{eq:local}.
\end{proof}

\subsection{Summing over the revealed sites}

\begin{proof}[Proof of Theorem~\ref{thm:dense}]
The regression error in the local bound reappears as a positive
increment of conditional variance. To sum these increments we sample
a configuration under the tilted law and reveal its occupations in
an independent uniform order. With \(m\) sites remaining, the
reference law is uniform on a smaller slice of some density
\(\alpha_m\). Use subscripts \(m\) for the preceding quantities
computed under the conditional tilt. On singleton slices take
\(D_m,V_m,R_m\) and the conditional entropy increment to be zero,
with \(d(0,0)=d(1,1)=0\).
The last site is determined, so the entropy chain rule gives
\begin{equation}\label{eq:reveal}
 \Ent(h)=\sum_{m=2}^n\frac1m\E\sum_{i\ {\rm remaining}} d(a_i,\alpha_m).
\end{equation}

Two averaging identities control the errors. For bounded \(f\),
\begin{equation}\label{eq:edgeavg}
 \E[f(\alpha_m)D_m]=\frac{m-1}{n-1}D_n\,\E f((1+Y)/m),
\end{equation}
where \(Y\) counts successes in \(m-2\) draws without replacement
from \(n-2\) items with \(k-1\) successes. Indeed the probability
of a revealed pattern under the tilt is its reference probability
times the conditional mean of \(h\). This cancels the normalization
of the conditional density by homogeneity. Each original edge then
survives with probability \(m(m-1)/(n(n-1))\), its rate changes
by \(n/m\), and its two sites contain one success.
For \(n\ge3\), the mean of \((1+Y)/m\) minus \(\theta=k/n\) is
\((1-2\theta)(n-m)/(m(n-2))=O(1/m)\). Its variance is \(O(1/m)\)
by the nonpositive pair covariances of the draws. For \(n=2\)
the sample is empty.

For \(m\ge3\) we have
\begin{equation}\label{eq:varstep}
 \E V_{m-1}=\frac{m-2}{m-1}\E V_m+\E R_m .
\end{equation}
Both sides vanish on singleton slices. Otherwise a function of
\(\eta_j\) is affine, so regression on this bit is exact.
Subtracting the new reference bias \((m\alpha_m-\eta_j)/(m-1)\)
gives the centered means for \(i\ne j\),
\[
 a_i-\frac{m\alpha_m-a_j}{m-1}
   +\left(\frac{C_{ij}}{v_j}+\frac1{m-1}\right)(\eta_j-a_j).
\]
The fluctuation has conditional mean zero, so the cross term
vanishes on squaring. Since \(\Var(\eta_j)=v_j\), its squared
contribution averaged over \(j\) is \(R_m\). The constant terms
have square sum \(V_m-m(a_j-\alpha_m)^2/(m-1)\), giving
\eqref{eq:varstep} upon averaging. Division by \(m-2\) and
telescoping yield
\[
 \sum_{m=3}^n\frac{\E R_m}{m-2}
 =\E V_2-\frac{V_n}{n-1}\le C D_n/(n-1)
\]
by \eqref{eq:edgeavg} and Lemma~\ref{lem:local}. At \(m=2\) the
off-diagonal covariance is \(-v_j\), so \(R_2=0\).

For \(\alpha_m\in[\delta/2,1-\delta/2]\) apply \eqref{eq:local}
in \eqref{eq:reveal}. Outside this interval we use
\(\sum_i d(a_i,\alpha_m)\le C D_m\). Indeed, for each \(i\)
on a nonsingleton conditional slice,
\[
 \sum_{j\ne i}\Phi_s(X_{ij},X_{ji})
 \ge \Phi_s\left(\sum_{j\ne i}X_{ij},\sum_{j\ne i}X_{ji}\right)
 =m F_s(a_i,\alpha_m).
\]
The inequality follows by convexity and homogeneity. The two sums
inside \(\Phi_s\) count the available zeros and ones, respectively.
Summing over \(i\) counts each pair twice, so \(g_s\ge1\) gives
the claim with \(C=2\).

Let \(f=1/g_s\) on the central interval and take \(f\) equal
to the preceding uniform upper bound \(C\) outside it.
By Lemma~\ref{lem:profile}, Taylor's formula about \(\theta\)
has an \(O_\delta((x-\theta)^2)\) remainder on the central
interval, uniformly for \(s\ge1\). The same bound holds outside
after increasing the constant since \(|x-\theta|\ge\delta/2\).
Thus \(\E f((1+Y)/m)=1/g_s(\theta)+O_\delta(1/m)\).
Combining the identities yields
\begin{align*}
 \Ent(h)
 &\le\sum_{m=2}^n\frac{\E[f(\alpha_m)D_m]}m
       +C\sum_{m=2}^n\left(\frac{\E V_m}{m^2}+\frac{\E R_m}m\right)\\
 &\le \left(\frac1{g_s(\theta)}+O_\delta(\log n/n)\right)D_n .
\end{align*}
Indeed the main weights sum to \((n-\sum_{m=1}^n1/m)/(n-1)\le1\).
The \(V_m\) sum costs \(O(D_n\log n/n)\) since
\(\E V_m\le C(m-1)D_n/(n-1)\), and the telescoping bound makes
the \(R_m\) sum \(O(D_n/n)\). This proves \eqref{eq:dense}.
Symmetry \(g_s(b)=g_s(1-b)\) and Lemma~\ref{lem:profile}
give \(1/g_s(\theta)=1/2+O_\delta((\theta-1/2)^2)\).
Dividing by \(1-r\) for \(r\in[q,p]\), integrating and using
the spectral test proves \eqref{eq:half}.

\paragraph{Allowing the density to vary.}
We now track the dependence on the bias as the interior interval
expands. In log odds \(\ell(x)=\log(x/(1-x))\), the binary rate
is uniformly Lipschitz.
\begin{equation}\label{eq:logit}
 |g_s(b')-g_s(b)|\le C|\ell(b')-\ell(b)| .
\end{equation}
Shifting both log odds by \(v=\ell(b')-\ell(b)\) sends \(a,b\)
to \(a',b'\). Each argument of \(\Phi_s\) in \(F_s\) is multiplied by
\[
 \frac{e^v}{(1-a+ae^v)(1-b+be^v)}\in[e^{-|v|},e^{|v|}].
\]
The same bounds hold for the divergence ratio. In
\(d(a,b)=\int_b^a(\ell(x)-\ell(b))\dd x\) the integrand
is unchanged under this substitution and the Jacobian lies in
the indicated interval. Thus the quotient changes by a factor in
\([e^{-2|v|},e^{2|v|}]\), also on the diagonal by continuity.
Taking infima bounds the change in \(\log g_s\) by \(2|v|\), which
implies \eqref{eq:logit} since \(1\le g_s\le2\).

Let \(u\) be large, \(\xi=e^{-u/100}\). We prove that for
\(2\xi\le\theta\le1-2\xi\),
\begin{equation}\label{eq:vary}
 \widehat B_r(\LL_k)-\widehat A_r(\theta)
 \le C\left(e^{-u/16}+e^{6u}/\sqrt n\right).
\end{equation}
On a conditional slice with \(\xi\le\alpha\le1-\xi\) we will show
\begin{equation}\label{eq:varylocal}
 g_s(\alpha)\sum_i d(a_i,\alpha)
 \le(1+C e^{-u/16})D+C e^{6u}\big(V/m+V\sqrt{R/m}\big).
\end{equation}
We may assume \(D\le2\sum_i d(a_i,\alpha)\le2m\), since otherwise
the desired local bound holds without error. The last inequality
uses \(d(a,\alpha)\le(a-\alpha)^2/[\alpha(1-\alpha)]\) and
\(V\le m\alpha(1-\alpha)\).

Clipping \(\ell(a_i)\) to \([\ell(\alpha)-u/s,\ell(\alpha)+u/s]\)
gives probabilities \(b_i\) of mean \(\beta\). We claim
\begin{align}
 \sum_i(a_i-b_i)^2&\le C e^{-u/4}D,\notag\\
 \sum_i\big(d(a_i,\alpha)-d(b_i,\alpha)\big)&\le C e^{-u/8}D.
 \label{eq:clipvar}
\end{align}
For \(1\le s\le2\), each clipped endpoint is within
\(\xi^{-1}e^{-u/2}\) of 0 or 1. At most \(4V/\xi^2\) sites are
clipped, since their distance from \(\alpha\) is at least \(\xi/2\).
The change in \(d\) at each is at most
\(C u\xi^{-1}e^{-u/2}\), by integrating
\(\ell(x)-\ell(\alpha)\) over the corresponding end interval.
Together with \(V\le CD\) this proves both estimates in this range.
For \(s\ge2\), on a clipped site the absolute
log ratio \(w\) of the two arguments of \(\Phi_s\) in
\(F_s(a_i,\alpha)\) satisfies \((s-1)w\ge u/2\).
The proof of \eqref{eq:growth}, retaining the exponential
\(e^{(s-1)w/2}\), gives
\(F_s(a_i,\alpha)\ge c e^{u/4}(a_i-\alpha)^2\).
Summing and using \(\sum_i F_s(a_i,\alpha)\le2D\) from the pair
sum and \(d(a_i,\alpha)\le2(a_i-\alpha)^2/\xi\) proves
\eqref{eq:clipvar}.

In particular \(m(\beta-\alpha)^2\le C e^{-u/4}D\), so
\(|\beta-\alpha|\le C e^{-u/8}\le\xi/2\).
By \eqref{eq:logit}, \eqref{eq:clipvar} and the identity used in
\eqref{eq:clipping} for changing the reference mass,
\[
 \sum_i F_s(b_i,\beta)
 \ge g_s(\alpha)\sum_i d(a_i,\alpha)-C e^{-u/16}D .
\]
Here we used \(\sum_i d(a_i,\alpha)\le2D\) and
\(m d(\beta,\alpha)\le C e^{-u/4}D/\xi\).

This time we keep the covariance term in the summation of
\eqref{eq:tangent}. On the clipping interval
\(\ell'\le C e^u/\xi\) and \(|K''|\le C(1+u)e^{2u}\) for all
log-odds differences there. Thus the mixed difference of the kernel
is bounded by \(C e^{6u}|b_i-\beta||b_j-\beta|\).
The product identity and the same diagonal and off-diagonal estimates
as in Lemma~\ref{lem:local} give
\[
 \sum_i F_s(b_i,\beta)\le D+
 C e^{6u}\big(V/m+V\sqrt{R/m}\big).
\]
This proves \eqref{eq:varylocal}. In \eqref{eq:reveal} the new
error is summable by Cauchy--Schwarz.
\[
 \sum_{m=2}^n\frac{\E[V_m\sqrt{R_m/m}]}m
 \le\left(\sum_m\frac{\E V_m^2}{m^2}\right)^{1/2}
     \left(\sum_m\frac{\E R_m}m\right)^{1/2}
 \le C D_n/\sqrt n .
\]
Indeed \(V_m^2\le m V_m\), so the first sum is \(O(D_n)\) by
\eqref{eq:edgeavg}, and the second is \(O(D_n/n)\) by
\eqref{eq:varstep}. The remaining sum
\(\sum_m\E V_m/m^2=O(D_n\log n/n)\) fits the same error bound.
In \eqref{eq:edgeavg} take \(f=1/g_s\) on
\([\xi,1-\xi]\) and \(f=2\) outside. By \eqref{eq:logit} and the
distance of \(\theta\) from the ends of that interval,
\(|f(x)-f(\theta)|\le C|x-\theta|/\xi\) for all \(x\in[0,1]\).
The resulting error is \(O(D_n/(\xi\sqrt n))\) by the variance
bound following \eqref{eq:edgeavg} and summation of \(m^{-1/2}\).
These estimates prove \eqref{eq:vary}.

\paragraph{Small ranks.}
By complementation take \(\theta\le1/2\). For \(r\ne0\) put
\[
 H_s(x)=\frac{\psi(x)}{\Phi_s(x,1)},\qquad H_s(1)=1/2 .
\]
For \(r<1\) this is \((1-r)J_r(x^{1/r})\). The density of a
uniformly marked member on a slice of rank \(j\) on \(N\) sites
is at most \(N/j\). It is the tilted probability of membership
divided by \(j/N\). Thus in the resampling step of
Proposition~\ref{prop:upper} the scalar inequality is needed only
up to this ratio. With \(N_j=n-k+j\), the same iteration gives
\begin{equation}\label{eq:cap}
 \widehat B_r(\LL_k)
 \le\frac nk\sum_{j=1}^k \frac1{N_j}
             \sup_{0<x\le N_j/j}H_s(x).
\end{equation}
This also holds at \(r=1\). At a mean-one density \(h\) the
resampling energy is then \(\E[(h-1)\log h]=\E\Phi_1(h,1)\),
and convexity and homogeneity still apply.

We compare each truncated supremum with the same binary test.
The function \(H_1(x)=x/(x-1)-1/\log x\) increases from 0 to 1
by \(2|\sinh(w/2)|\ge|w|\), \(w=\log x\). For \(s>1\), \(w>0\),
\[
 \frac{\Phi_s(x,1)}{\Phi_1(x,1)}
  =\frac{\sinh(sw/2)}{s\sinh(w/2)}
   \frac{\sinh((s-1)w/2)}{(s-1)w/2}
\]
increases in \(w\), since \(z\coth z\) increases for \(z>0\).
Thus \(H_s(x)\le H_1(x)\le1/2\) for \(x<1\), and for \(x\ge X>1\)
\[
 H_s(x)-H_s(X)\le H_1(x)-H_1(X)
 \le \frac{\log(x/X)}{(\log X)^2}.
\]
Indeed \(\Phi_1/\Phi_s\) is nonincreasing and at most one on
this ray, so it can only reduce the increment of \(H_1\).
The term \(x/(x-1)\) is decreasing there.
For \(1<x\le X\) a density proportional to \((x,1)\) gives
\[
 \widehat A_r(\theta)\ge
 \frac{\theta\psi(x)-\psi(1+\theta(x-1))}
      {\theta(1-\theta)\Phi_s(x,1)}
 \ge H_s(x)-\theta X .
\]
Indeed nonnegativity of the numerator allows us to drop the factor
\(1/(1-\theta)\). Since \(\psi(1+y)\le y^2\) for \(y\ge0\) and
\(\Phi_s(x,1)\ge(x-1)\log x\ge(x-1)^2/x\), the loss is at most
\(\theta x\). The limiting test at 1 covers \(x\le1\) as well.
Taking \(X=\theta^{-1/2}\) and
using \(1-H_1(X)\le1/\log X\) already gives an error of at most
\(\theta/(1-\theta)+\sqrt\theta+2/\log(1/\theta)\).

For a sharper estimate write \(L=\log(1/\theta)\) and, for large
\(L\), take \(X=1/(\theta L^2)\). Then \(\log X\ge L/2\) and
\(\log((N_j/j)/X)\le 2\log L+\log(k/j)\). The average of
\(\log(k/j)\) over \(1\le j\le k\) is at most 1 by integration.
Since \(n/N_j\le1/(1-\theta)\) and \(H_s\le1\),
\eqref{eq:cap} now gives
\begin{equation}\label{eq:sparseprofile}
 0\le\widehat B_r(\LL_k)-\widehat A_r(\theta)
       \le C\frac{\log L}{L^2}.
\end{equation}
Finally put \(u=(\log n)/16\) in \eqref{eq:vary}. Its error
is \(O(n^{-1/256}+n^{-1/8})\). On the remaining ranks after complementation,
\(L\ge(\log n)/1600-\log 2\), so \eqref{eq:sparseprofile} proves
\eqref{eq:allranks}. The order zero difference vanishes. Since
\(\widehat A_r\ge1/2\), both comparisons hold also in relative error.
\end{proof}

\subsection{Local stability at half rank}

At half rank the limiting normalized cost is \(1/2\).
Mergen~\cite[Proposition~2]{Mergen} announces strict finite-size
gaps for the modified inequality at \(n=4,6\) using radial
densities. We ask when the gap can already be detected arbitrarily
close to a constant. Write
\(D_s(h)\) for the normalized energy \(D\) on the full slice, and
\(\omega=s(s-1)\).

\begin{theorem}[Stability near constants]\label{thm:stability}
Let \(n=2k\) and \(1\le s<\infty\). There are positive densities
arbitrarily close to 1 with \(D_s(h)<2\Ent(h)\) exactly in the cases
\[
 n=4,\quad 0\le\omega<1/4,
 \qquad\text{or}\qquad
 n=6,\quad \omega=0 .
\]
In every other case \(D_s(h)>2\Ent(h)\) for all sufficiently close
nonconstant densities, with the neighborhood allowed to depend on
\(n,s\).
\end{theorem}

\begin{proof}
For two sites the unique minimum in Lemma~\ref{lem:profile} at
bias \(1/2\) is on the diagonal. For \(n\ge4\) put \(L=\LL_k\)
and \(\xi_i=2\eta_i-1\). The second variation vanishes precisely
on the gap eigenspace, which consists of
\[
 F=\sum_i a_i\xi_i,\qquad \sum_i a_i=0.
\]
Indeed by \eqref{eq:grad} each exchange difference of a gap
eigenfunction is constant on its connected smaller slice. These
constants add along triples since \(k-1\le n-3\) leaves a common
\((k-1)\)-set avoiding the triple. They are therefore differences
\(2(a_i-a_j)\), with the factor two converting occupations to spins.
Centering the coefficients leaves the function unchanged. Subtracting
this linear function leaves a constant, zero by centering.
The converse follows from the membership test. Since
complementation changes \(F\) to \(-F\), Theorem~\ref{thm:finite}
already gives the exact spectral time on an interval about zero
at each fixed half rank.

Write \(A=\sum_i a_i^2,\ B=\sum_i a_i^4,\ v=\E F^2=nA/(n-1)\).
The centered square satisfies
\[
 L(F^2-v)=\lambda_2(F^2-v),\qquad \lambda_2=2(n-1)/n .
\]
Indeed \(L F^2=2F^2-n^{-1}\sum_{i<j}(a_i-a_j)^2(\xi_i-\xi_j)^2\),
and the sum is \(2nA+2F^2\) since \(\sum_i\xi_i=0\) gives
\(\sum_{i<j}(a_i-a_j)^2\xi_i\xi_j=-F^2\).

On the mean-one hyperplane write
\(\mathcal D(h)=D_s(h)-2\Ent(h)\). Its Hessian at 1 is \(2(L-I)\).
On the centered orthogonal complement of the gap eigenspace this
operator is positive definite, and the mixed block vanishes. The
analytic implicit function theorem applied to the projected gradient
therefore gives a unique nearby critical point \(w=w(zF)=O(z^2)\)
in the complementary variables for each small gap component \(zF\).
In a smaller ball the complementary Hessian stays uniformly positive,
so for every nearby complementary vector \(w'\),
\[
 \mathcal D(1+zF+w')\ge \mathcal D(1+zF+w(zF))
                       +c\|w'-w(zF)\|^2 .
\]
For zero gap component this proves strict positivity away from 1.
Otherwise we may normalize \(v=1\). Compactness of this sphere makes
the Taylor remainders uniform for fixed \(n,s\), even along paths
whose direction changes with \(z\).

Put \(\mathcal E_4(F)=(2n)^{-1}\sum_{i<j}\E(F-F\circ S_{ij})^4\).
For a complementary vector \(G\), the coefficient of \(z^4\) in
\(\mathcal D(1+zF+z^2G)\) is
\begin{equation}\label{eq:fourth}
 \ip{G}{(L-I)G}-\tfrac12\ip{G}{L F^2}
 +\tfrac16\E F^4+\frac{\omega}{12}\mathcal E_4(F).
\end{equation}
The cubic term vanishes by \(\E F^3=0\). When \(\omega=0\), the
terms in \(\E F^2G\) from \(\ip{h}{L\log h}\) and \(2\E[h\log h]\)
cancel since \(LF=F\). For the correction the hyperbolic sine
formula with \(u=\log(x/y)\) gives
\[
 \frac{\Phi_s(x,y)}{\Phi_1(x,y)}
 =1+\frac{\omega}{12}u^2+
    \frac{\omega(2\omega-1)}{720}u^4+O_s(u^6).
\]
Stationarity in \eqref{eq:fourth} gives
\(2(L-I)G_*=\tfrac12 LF^2\), so the leading coefficient of \(w\) is
\[
 G_*=\frac{\lambda_2}{4(\lambda_2-1)}(F^2-v),
\]
which is complementary by symmetry under set complementation.
The minimum is
\[
 \tfrac16\E F^4-\frac{\lambda_2^2}{16(\lambda_2-1)}(\E F^4-v^2)
        +\frac{\omega}{12}\mathcal E_4(F).
\]

For distinct indices the expectations of products of two and of
four spins are \(-1/(n-1)\) and \(3/((n-1)(n-3))\), respectively,
by multiplying \(\sum_i\xi_i=0\) by one or three distinct spins
and taking expectations. Expanding and using \(\sum_i a_i=0\) gives
\[
 \E F^4=\frac{3n(n-2)A^2-2n^2 B}{(n-1)(n-3)},\qquad
 \mathcal E_4(F)=\frac4{n-1}(nB+3A^2).
\]
The edge identity uses \(\E(\xi_i-\xi_j)^4=8n/(n-1)\) and
\(\sum_{i<j}(a_i-a_j)^4=nB+3A^2\). In the minimum the coefficient
of \(\E F^4\) is \(-(n^2-2n+3)/(12n(n-2))<0\).
Thus the minimum strictly increases with \(B\), even at \(\omega=0\).
By Cauchy--Schwarz \(B\ge A^2/n\), with equality precisely for equal
magnitudes with balanced signs. The least quartic coefficient divided
by \(v^2\) is
\begin{equation}\label{eq:quarticmin}
 \frac{n-1}{6n^2}\left(\frac{n-6}{n-3}+8\omega\right).
\end{equation}
A negative value gives a violating path with correction \(z^2G_*\).
A positive value gives uniform local positivity. In the two remaining
cases the minimum vanishes and the sixth-order signs differ.

For \(n=6,\ s=1\), take a fixed triple and let \(j\) count its
occupied sites. In increasing order \(j=0,1,2,3\), use the density
\[
 \big(1+a(z),1+b(z),1+b(-z),1+a(-z)\big),
\]
where
\[
 a(z)=3z+\tfrac92 z^2+4z^3,\qquad
 b(z)=z-\tfrac12z^2-\tfrac43z^3 .
\]
The masses are \((1,9,9,1)/20\) and the successive edge weights
are \((3,12,3)/40\), since the upward rate is \((3-j)^2/6\).
The density has mean one. To see the sixth-order term, replace the
cubic coefficients by \(3c,-c\). The series for \(D_1\) and
\(2\Ent\) both start with \(9z^2/5+3z^4/20\). Expanding
\(\log(1+x)\) in the edge and vertex sums gives respective
coefficients of \(z^6\)
\[
 \frac{18c^2}{5}-9c+\frac{273}{50},\qquad
 \frac{9c^2}{5}-\frac{21c}{5}+\frac{237}{100}.
\]
Their difference is \(3(60c^2-160c+103)/100=-11/100\) at \(c=4/3\).
The first component has values \((3,1,-1,-3)\), with
\(v=9/5\), and the quadratic correction is \(G_*\). The cubic
perturbation does not affect \eqref{eq:fourth} since
\((L-I)F=0\). Odd coefficients vanish by symmetry.

For \(n=4\) the balanced direction can be scaled to have values
\(1,-1\) on two complementary sets and zero elsewhere.
With the correction \(G_*\) the density values there are
\(a_\pm=1\pm z+z^2/2\), and the other four equal \(b=1-z^2/4\).
The energy is \((\Phi_s(a_+,b)+\Phi_s(a_-,b))/6\).
At \(\omega=1/4\) the series for the energy and twice the entropy
both begin with \(z^2/3+z^4/72\). Their sixth coefficients are
\(13/540\) and \(17/1440\), respectively. Hence
\[
 \mathcal D(1+zF+z^2G_*)=\frac{53}{4320}z^6+O(z^8).
\]
This is also the sixth coefficient after minimization. In fact,
complementation fixes the complementary subspace pointwise, since
the three-dimensional odd subspace is exactly the first eigenspace.
By uniqueness \(w\) is even in \(z\), so \(w=z^2G_*+O(z^4)\).
Stationarity at \(w\) and boundedness of the Hessian make the
change in value \(O(z^8)\). Thus the minimized function, even in
\(z\), has positive sixth coefficient at each normalized balanced
direction. By continuity it has a common positive lower bound for
that coefficient on neighborhoods of these finitely many directions,
where the quartic is nonnegative. On the compact remainder of the
sphere the quartic has a positive lower bound. The uniform remainder
estimate now gives strict local positivity.
\end{proof}

This test is local. For \(n\ge8\) it excludes small perturbations
at each fixed size but does not identify the global extremizers.
For \(n=4\) recall \(t_0=\frac12\log((1-q)/(1-p))\).
If \(p<1\) and \(p^2>4(1-p)\), then for \(q<p\) sufficiently close
to \(p\) we have
\[
 t_0<T^-_{p,q}(\LL_2)<T^{\rm ran}_{p,q}(\LL_2)
       \le\int_q^p B_r(\LL_2)\dd r .
\]
Indeed a violating density at \(\omega=(1-p)/p^2\) gives
\(u=h^{1/p}\) with \(\pi u^p=1\). By \eqref{eq:deriv}, the function
\(q\mapsto\log M_q(P_{2,t_0}u)-\log M_p(u)\) vanishes at \(q=p\)
and has left derivative \((2\Ent(h)-D_s(h))/(2p^2)>0\) there,
since \(\partial_q t_0|_{q=p}=-1/[2(1-p)]\).
The difference is therefore negative just to the left of \(p\).
Closedness gives the first strict inequality. Theorem~\ref{thm:finite}
gives the second.

\section{Observing a block of labels}\label{sec:block}

We now add an observed label at each step, keeping the number of
occupied labels fixed. For \(1\le d\le n\) let \(T_d\) denote the
time in \eqref{eq:time} for functions of the first \(d\) occupations.
By symmetry it is the threshold for functions of at most \(d\) labels.
For \(0<\theta<1\) write \(T_{\rm bit}(\theta)\) for the time at
orders \(p,q\) for unit-rate resampling of a Bernoulli variable of
mean \(\theta\). At 0 and 1 this notation denotes the one-sided
limits from the interior. The time on a singleton itself is zero.

\begin{theorem}[Observed labels]\label{thm:block}
For fixed finite \(q<p<1\), all \(1\le k<n\), \(\theta=k/n\)
and \(1\le d\le n\),
\begin{equation}\label{eq:block}
 0\le T_d-T_{\rm bit}(\theta)\le C_{p,q}\frac{d-1}{n}.
\end{equation}
In particular, if \(d=o(n)\) and \(k/n\to\theta_0\in[0,1]\),
then \(T_d\to T_{\rm bit}(\theta_0)\), with endpoint limits
\(T_{\rm bit}(0)=T_{\rm bit}(1)=\tau\).
As \(k/n\to0\),
\begin{equation}\label{eq:blockexp}
 T_d=\tau-c_{p,q}\frac kn+
 O_{p,q}\left(\frac{k^2}{n^2}+\frac{d-1}{n}\right),
\end{equation}
where \(c_{p,q}>0\) off conjugacy and \(c_{p,q}=0\) on it.
Thus for \(d=o(k)\) the first-order term is the one-bit term.
\end{theorem}

For a static slice of bias \(\theta\), Filmus and Mossel
\cite[Lemma~7.1 and Theorem~7.2 in the full paper]{FM} compare
expectations under the slice and product laws for functions bounded
by one on \(o(n\theta(1-\theta))\) coordinates, as
\(n\theta(1-\theta)\to\infty\). At fixed interior density this allows
\(o(n)\) coordinates. Our two-time comparison must handle arbitrary
positive inputs with constant one. Even a small multiplicative loss
would leave inputs near a constant undecided. We therefore condition
on the two observed words and compare the next bit.

\subsection{Conditioning on both observed words}

Fix \(t>0\). Let \(X,Y\) be the words on the first \(j\) labels
at times 0 and \(t\) in stationarity, \(0\le j<d\). Denote the
occupations of label \(i=j+1\) by \(U,V\) at the respective times.
Write \(N=n-j\), and for a word \(x\) of weight \(|x|\) put
\[
 h_1(x)=k-|x|,\qquad h_0(x)=N-h_1(x),\qquad
 \alpha_x=h_1(x)/N .
\]
Only feasible words are considered. The observed word is a Markov
chain. Each observed zero flips at rate \(h_1(x)/n\), each observed
one at rate \(h_0(x)/n\), and observed sites exchange at rate \(1/n\).
Write \(K_t\) for its kernel. Given \(X=x,Y=y\), the two bit
marginals are Bernoulli with means \(\alpha_x,\alpha_y\), respectively.
Indeed the transition to \(y\) depends on the starting configuration
only through \(x\), and the reverse statement follows by reversibility.

Suppose both means are interior. Let \(K^-_t\) be the word kernel
after deleting one occupied and one vacant unobserved site,
with denominator still \(n\). Its state space consists of the words
with \(0<\alpha_x<1\). We claim
\begin{align}
 \E[V\mid X=x,Y=y,U]
   &=\alpha_y+\lambda_{xy}(U-\alpha_x),\notag\\
 \lambda_{xy}&=e^{-t}\frac{K^-_t(x,y)}{K_t(x,y)}
 \le e^{-Nt/n}\min_{a=0,1}\frac{h_a(y)}{h_a(x)} .
 \label{eq:bitkernel}
\end{align}
For another unobserved label \(v\), set
\(G=(\eta_i-\eta_v)\ind_{\{\text{word}=y\}}\).
Its exchange difference on the deleted space is twice the word
indicator. Heat commutes with the swap, so \(P_{k,t}G\) is also
antisymmetric. Its difference is twice its value on orientation
\((1,0)\). The factors of two cancel in the exponentiated
\eqref{eq:grad}, giving the heated value
\((\eta_i-\eta_v)e^{-t}K^-_t(x,y)\) at the starting configuration.
Equal occupations give zero by symmetry. The identity holds at
every nontrivial rank. Summing over the hidden labels, including
the zero term at \(i\), gives \(N(V-\alpha_y)\) on \(Y=y\) and
\(N(U-\alpha_x)\) initially. Conditioning on \(X=x,U\) and dividing
by \(NK_t(x,y)>0\) proves the formula.

Each observed site loses \(1/n\) of flip rate after deletion.
The original holding rate includes jumps out of the reduced word
space, so the total rate drops by exactly \(j/n\).
For each allowed jump \(x\to x'\), the ratio of
the new rate to the old one is at most \(h_a(x')/h_a(x)\) for
\emph{each} \(a=0,1\). An internal swap preserves both counts.
A flip consuming a hidden bit of type \(a\) has rate ratio
\((h_a(x)-1)/h_a(x)\), and the other count increases. Along any
path the ratios telescope for either choice of \(a\). The holding
factors contribute \(e^{jt/n}\). Integrating over the jump times
and including the additional paths available in the original chain
gives \eqref{eq:bitkernel}.

Consequently, conditional on \(x,y\), the transition \(U\mapsto V\)
factors as resampling at bias \(\alpha_x\) for time \(Nt/n\)
followed by a Markov kernel with mean function
\[
 z\longmapsto\alpha_y+e^{Nt/n}\lambda_{xy}(z-\alpha_x),
 \qquad z\in\{0,1\}.
\]
Indeed the two ratio bounds say exactly that these values lie in
\([0,1]\). The kernel sends the first marginal to the second, so
Jensen's inequality applies even when the biases differ. If \(U\)
is deterministic the comparison follows by averaging. If \(V\) is
deterministic the input is constant on its support. This also covers
\(N=1\). The empty prefix supplies a nondegenerate bit, so the
following maximum is nonempty.
\begin{equation}\label{eq:prefix}
 T_d\le \max_{\substack{0\le j<d,\ x\ {\rm feasible}\\0<\alpha_x<1}}
           \frac{T_{\rm bit}(\alpha_x)}{1-j/n}.
\end{equation}
To check the induction, take \(t\) at least the right side, let
\(Q_{xy}\) be the conditional bit kernel, and let \(g_y(z)=g(y,z)\).
Then \(M_q^{U\mid x}(Q_{xy}g_y)\ge G(y):=M_p^{V\mid y}(g_y)\).
Since \(Y\) given \(X,U\) has law \(K_t(X,\cdot)\), concavity gives
\[
 M_q^{U\mid x}\left(\sum_y K_t(x,y)Q_{xy}g_y\right)
     \ge (K_tG)(x).
\]
The \((j+1)\)-word itself evolves autonomously by the same rate
calculation, so the mixture is the full heat output for \(g\).
Its outer \(q\)-mean dominates \(M_p(G)=M_p(g)\) by the induction
hypothesis for \(j\) observations, starting with the empty word.
Nesting at zero uses logarithms. This proves \eqref{eq:prefix} at
one common time.

\subsection{Dependence on the bias}

On compact subintervals of \((0,1)\), \(T_{\rm bit}\) is Lipschitz.
Indeed the kernel from bias \(a\) to bias \(b\) with mean function
\(z\mapsto b+\lambda(z-a)\) is stochastic for
\(0\le\lambda\le m(a,b):=\min(b/a,(1-b)/(1-a))\).
Going from \(a\) to \(b\), resampling at \(b\), and returning to
\(a\), with maximal slopes on the outside steps, gives resampling
at \(a\) with the product of the three slopes. With
\(\ell(a)=\log(a/(1-a))\), Jensen in both directions gives
\[
 |T_{\rm bit}(a)-T_{\rm bit}(b)|
 \le -\log\big(m(a,b)m(b,a)\big)=|\ell(a)-\ell(b)|.
\]

At the endpoints we derive the one-bit expansion in the original
orders \(p,q\), without the duality change in
Correia~\cite[Theorem~3, (5.2)]{Correia}. In the conjugate case
Lemmas~\ref{lem:scalar} and~\ref{lem:rare} give the constant time
\(\tau\). Otherwise put \(\eps=\theta\) and normalize the arithmetic
mean to one. Let the rare value be \(x\in(0,1/\eps)\) and the
common value be \(y=1-\eps(x-1)/(1-\eps)\).
Let \(h=M_p(x,y)\) under that law. By \eqref{eq:margin} the relevant
margin at correlation \(\rho\) is
\[
 \eps\Delta_\rho(x)+(1-\eps)\Delta_\rho(y)+F_p(h)-F_q(h).
\]
Fix a small closed interval about \(x_*\) avoiding 1. For \(\rho\)
sufficiently close to \(\rhot\) and then \(\eps>0\) sufficiently
small, a negative margin requires \(x\) in this interval. Indeed,
outside it \(\Delta_\rho\ge0\) by strict curvature at 1, the tail
bounds and uniqueness in Lemma~\ref{lem:scalar}. Also
\(F_p(h)\ge F_q(h)\). If \(y\) is in the interval, the bound
\(y\le1/(1-\eps)\) rules out an interval above 1. Below 1,
\(\eps x=1-(1-\eps)y\) is bounded away from zero, so linear growth
gives a uniform positive lower bound on \(\eps\Delta_\rho(x)\).
This covers the negative part of \(\Delta_\rho(y)\), which tends
uniformly to zero as \(\rho\to\rhot\).

Write \(G(\eps,\rho,x)\) for the margin divided by \(\eps\).
The undivided margin is analytic near \((0,\rhot,x_*)\) and vanishes
identically at \(\eps=0\), also for a geometric mean. Thus \(G\)
extends analytically with \(G(0,\rho,x)=\Delta_\rho(x)\).
With \(A=-\partial_\rho\Delta_\rho(x_*)|_{\rho=\rhot}>0\),
the determinant of the Jacobian of \((G,G_x)\) in \((\rho,x)\)
at contact is \(-A\Delta_{\rhot}''(x_*)\ne0\).
The implicit function theorem gives analytic functions
\(\rho(\eps),x(\eps)\) for which the minimum is zero. Indeed \(G\)
is strictly convex in \(x\) on a sufficiently small contact interval.
Localization gives feasibility there and outside it at this
correlation. Increasing \(\rho\) slightly makes the minimum negative.
Since feasible correlations form an initial interval, this is the
global threshold.

At contact \(G_x=0\), so differentiating the zero value gives
\(\rho'(0)=G_\eps/A\). Expanding \(y\) and
\(h=1-\eps\Psi_p(x)+O(\eps^2)\), we obtain
\(2G_\eps=\Delta_{\rhot}''(1)(x_*-1)^2+(p-q)\Psi_p(x_*)^2\).
Taking the negative logarithm contributes the factor \(1/\rhot\).
Thus
\[
 T_{\rm bit}(\eps)=\tau-c_{p,q}\eps+O_{p,q}(\eps^2),\qquad
 c_{p,q}=\frac{\Delta_{\rhot}''(1)(x_*-1)^2+
                     (p-q)\Psi_p(x_*)^2}{2\rhot A}>0 .
\]
This local regularity at zero, symmetry at one and the compact
interior estimate give a Lipschitz bound on the closed interval
with the stated endpoint convention.

\begin{proof}[Proof of Theorem~\ref{thm:block}]
One label gives the lower bound. Write \(L_b\) for a Lipschitz
constant of \(T_{\rm bit}\). For \(j<d\) with \(d-1\le n/2\),
\(|\alpha_x-\theta|\le j/(n-j)\le2j/n\). Since \(T_{\rm bit}\le\tau\),
each term in \eqref{eq:prefix} is at most
\(T_{\rm bit}(\theta)+(4L_b+2\tau)j/n\). For \(d-1>n/2\) we have
\(2(\log 2)I_{p,q}\le4(\log 2)I_{p,q}(d-1)/n\) for the universal
bound from
Section~\ref{sec:entropy}. This proves \eqref{eq:block}, and the
one-bit expansion gives \eqref{eq:blockexp}. When \(k/n\to0\)
and \(d=o(k)\), both errors are \(o(k/n)\).
\end{proof}

\subsection{Relative perturbations of joint laws}

How much does a small relative change in a joint law affect the
comparison? The answer applies without a Markov structure. On the
slice, comparing whole transition probabilities yields an
\(O_{\delta,p,q}(d^2/n)\) bound in the interior. We prove the
transfer estimate separately to explain this loss of a factor of
\(d\). For a finite joint law \(\mu\) write
\(\mu(fg)=\E_\mu[f(X)g(Y)]\), taking means under the respective
marginals. Say that \(\mu\) satisfies the comparison at \(a,b<1\) if
\[
 \mu(fg)\ge M_a(f)M_b(g)\qquad(f,g>0).
\]
For the stationary joint law of a reversible kernel this is the
norm comparison from \(a\) to \(b'=b/(b-1)\). Indeed
\(M_{b'}(u)=\inf_{M_b(g)=1}\E(ug)\) by reverse H\"older.
To see this, normalize \(M_{b'}(u)=1\), use
\(xy\ge1+F_{b'}(x)+F_b(y)\) by minimizing \(xy-F_{b'}(x)\)
at \(x=y^{b-1}\), and take \(g=u^{b'-1}\). This includes \(b=0\).
For independent pairs the joint comparison tensorizes by applying
it first conditionally in one pair and then to the conditional means.
Kamath and Anantharam~\cite[Definition~4 and Remark~7 in the
full paper]{KA} describe the hypercontractivity ribbon. At fixed
output order below 1 its boundary input order is upper semicontinuous
in total variation on fixed finite alphabets. We need a quantitative
bound independent of the alphabet sizes.

\begin{lemma}\label{lem:perturb}
Fix \(a,b<1\). There exists \(c_{a,b}>0\) with the following
property for all sufficiently small \(h>0\). Suppose \(\mu\)
satisfies the comparison at \(a+h,b+h\). If another probability
law \(\nu\) satisfies
\((1-\eta)\mu\le\nu\le(1+\eta)\mu\) pointwise with
\(0\le\eta\le c_{a,b}h\), then \(\nu\) satisfies the comparison
at \(a,b\).
\end{lemma}

\begin{proof}
Fix \(h_0>0\) with \(a+h_0,b+h_0<1\). For \(0<h\le h_0\) and
\(r=a,b\), write \(D_r(x)=(F_{r+h}(x)-F_r(x))/h\). Uniformly,
\begin{align*}
 |F_r(x)|&\le C\big(\sqrt{D_r(x)}+D_r(x)\big),\\
 \Gamma(x,y)&:=xy-1-F_a(x)-F_b(y)
             \ge-C\big(D_a(x)+D_b(y)\big).
\end{align*}
Indeed
\(D_r(x)=\int_0^{\log x}e^{rv}(e^{hv}-1)\dd v/h\).
For \(|\log x|\le1\) this is comparable to \((\log x)^2\).
On either tail it is bounded below by a positive constant and
controls \(|F_r(x)|\). For \(v\le-1\) the reversed orientation
cancels the sign and \(|e^{hv}-1|/h\ge(1-e^{-h})/h\).
For \(v\ge1\) the ratio is at least one.
Near \((1,1)\) the constant and linear terms of \(\Gamma\) vanish.
Elsewhere one of the \(D\)'s is bounded below, so the first estimate
and \(xy\ge0\) give the second.

For \(\eta<1\) the two laws have the same support. Normalizing the
means under \(\nu\) to 1 gives \(\nu F_a(f)=\nu F_b(g)=0\). Write
\[
 A=\mu F_a(f),\quad U=\mu D_a(f),\qquad
 B=\mu F_b(g),\quad V=\mu D_b(g).
\]
The relative bounds and Cauchy--Schwarz give
\(|A|\le C\eta(\sqrt U+U)\), and similarly for \(B,V\).
Since \(F_r(M_r(f))=\mu F_r(f)\) for means under \(\mu\) and
\(F_r(x)\le x-1\), the two higher-order means under \(\mu\)
are at least \(1+A+hU\) and \(1+B+hV\).
For small \(\eta/h\) the bounds are positive, since
\(A+hU\ge hU/2-C\eta\sqrt U\ge-C'\eta^2/h\), and likewise for
\(B+hV\). The comparison under \(\mu\) therefore yields
\[
 \mu\Gamma(f,g)\ge h(U+V)+(A+hU)(B+hV)\ge \tfrac h2(U+V).
\]
For the last step, if \(A+hU<0\), then
\(\sqrt U\le C\eta/h\) and
\(|A+hU|\le C\eta\sqrt U\). Multiplying by
\(|B+hV|\le C(hV+\eta\sqrt V)\) costs at most
\(C\eta^2(U+V)\). The other sign choice is symmetric.
Finally, writing \(\Gamma_-\) for the negative part,
\[
 \nu\Gamma\ge(1-\eta)\mu\Gamma-2\eta\mu\Gamma_-\ge0
\]
since the coefficient of \(U+V\) is at least
\((1-\eta)h/2-2C\eta\), nonnegative for sufficiently small
\(\eta/h\). The normalization gives \(\nu(fg)-1=\nu\Gamma\),
including when \(U+V=0\).
\end{proof}

\paragraph{Comparison with product transitions.}
To see the scale of this perturbation estimate, suppose
\(\delta\le\theta\le1-\delta\), \(0<\delta<1/2\), and \(d^2/n\)
is small enough in terms of \(\delta\) that \(d\le\min(k,n-k)\).
The block then has full support. Its stationary
probability at a word of weight \(j\) is
\((k)_j(n-k)_{d-j}/(n)_d\), with falling factorials. Relative
to the product Bernoulli law this is \(1+O_\delta(d^2/n)\),
by summing the logarithms of the factors.

We claim the same relative comparison for every transition
probability, uniformly on any fixed compact time interval in
\((0,\infty)\), with constants also depending on that interval.
Let \(P_t\) denote independent unit-rate resampling on the \(d\)
bits. The block evolves autonomously, since its jump rates
depend only on the observed word. Write its matrix of rates
as the product rate matrix plus \(E\), using nonnegative
off-diagonal entries for the two rate matrices.
At weight \(j\) the flip rates per zero and per one are
\((k-j)/n\) and \((n-d-k+j)/n\). The remaining moves transpose
two block sites at rate \(1/n\). Hence
\[
 (Ef)(x)=\sum_{|S|\le2}e_S(x)f(x\mathbin{\triangle} S),
 \qquad \sum_S\|e_S\|_\infty\le C d^2/n ,
\]
identifying a word with its set of ones. Indeed each single flip
has rate difference at most \(d/n\) in absolute value, each
double flip at most \(1/n\), and the diagonal term
\(S=\varnothing\) is bounded by the sum of the move-rate errors
since rows sum to zero.

The absolutely convergent Duhamel series for the finite block
semigroup counts the sites affected by inserted flips. In a term
with \(l\) insertions of \(E\), bounding the coefficients for each
fixed sequence of flip sets by their suprema leaves a product
of independent resampling steps of total duration \(t\) interspersed
with those deterministic flips. It factors over coordinates. All
but at most \(2l\) factors agree exactly with those of \(P_t\).
Each one-bit entry at time \(t\) is at least
\(\kappa=\delta(1-e^{-t})>0\).
Thus the kernel is at most \(\kappa^{-2l}P_t\) entrywise.
The time simplex has volume \(t^l/l!\), so the relative error
is at most \(\exp(Ctd^2/(n\kappa^2))-1\), proving the claim.

With \(a=p,\ b=q/(q-1)\), set \(h=C_{\delta,p,q}d^2/n\).
We choose the coefficient large enough for Lemma~\ref{lem:perturb},
then restrict \(d^2/n\) so that \(a+h,b+h<1\) and \(h\) is small.
The one-bit comparison at \(a+h,b+h\) holds by time
\(T_{\rm bit}(\theta)+O_{p,q}(h)\). Indeed one can first pass
from \(p+h\) to \(p\), then from
\(p\) to \(q\), then from \(q\) to
\((b+h)'=q-h/[(1-b)(1-b-h)]\). The first and last steps each
cost \(O_{p,q}(h)\) by Lemma~\ref{lem:B} and
\eqref{eq:integrate}. The total time stays in
\([t_0,\tau+1]\) by the spectral test and Lemma~\ref{lem:scalar},
where \(t_0=\frac12\log((1-q)/(1-p))>0\).
Tensorization gives the product comparison at this time.
Multiplying the two relative estimates for the stationary law and
the transition gives a joint relative error \(O_{\delta,p,q}(d^2/n)\).
Lemma~\ref{lem:perturb} transfers the comparison to the slice.
The sharper bound in \eqref{eq:block} comes from testing each
conditional transition separately.

For a fixed limiting density in \((0,1/2)\) the centered bit has
nonzero third moment. Theorem~\ref{thm:finite} thus separates the
one-bit time from the integrated one-bit cost. Every sublinear
block has the one-bit limit, but the unrestricted time at these
densities remains undetermined. In the sparse regime
\eqref{eq:blockexp} gives the first correction for \(d=o(k)\).
The unrestricted correction for growing ranks remains open.

\clearpage
\paragraph{Finite checks.}
The accompanying program checks the heat equation and
\eqref{eq:extend} over the rationals for 189 distance cases through
\(n=14\). It counts marked exchanges and tests positivity and both
marginals at three rational heat parameters. Numerical tests compare
selected rank-one margins and the quotient in \eqref{eq:lower}
with direct calculations. The proofs of the limits and strict
separation do not use these checks.

\paragraph{Formalization.}
The \href{https://doi.org/10.5281/zenodo.25701359}{archived Lean~4 development}
proves the 16 numbered results in this paper (companion archive \texttt{slice-reverse-hypercontractivity-lean4-v113.tar.gz}). These are
Theorems~\ref{thm:slice}, \ref{thm:cost}, \ref{thm:range}, \ref{thm:finite},
\ref{thm:dense}, \ref{thm:stability} and~\ref{thm:block},
Propositions~\ref{prop:one} and~\ref{prop:upper}, and Lemmas~\ref{lem:scalar},
\ref{lem:rare}, \ref{lem:extend}, \ref{lem:B}, \ref{lem:profile}, \ref{lem:local} and~\ref{lem:perturb}.
For the bound over all ranks in Theorem~\ref{thm:dense}, the proof uses
the sufficient threshold \(\log n\ge 10^{10}\) and coefficient \(21{,}000{,}000\).
Informal remarks and the checks in \texttt{verify.py} lie outside the formalization.

\section*{Author contributions and use of AI}
\begingroup
\hyphenpenalty=10000
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\end{document}